\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{array,booktabs,tabularx}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}\newtheorem{introtheorem}[theorem]{Theorem}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\RP}{\mathbb{RP}}
\newcommand{\Id}{\operatorname{Id}}\newcommand{\ord}{\operatorname{ord}}
\newcommand{\dd}{\mathrm d}\newcommand{\Res}{\operatorname{Res}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\title[Eventual interval preservation]{Eventual interval preservation: polynomials in Jacobi operators and fourth-order criteria}
\author{Seokho Jin}
\address{Department of Mathematics, Chung-Ang University, 84 Heukseok-ro, Dongjak-gu, Seoul 06974, Republic of Korea}
\email{archimed@cau.ac.kr}
\date{}
\begin{document}
\begin{abstract}
Even when the limiting minimal invariant set of a nondegenerate differential
operator is an interval, that interval need not be invariant in all sufficiently
large degrees. We prove finite stabilization for polynomial
functions of the Jacobi operator $J_{a,b}=x(x-1)D_x^2+((a+b)x-a)D_x$,
where $D_x=d/dx$.
The condition $a,b>0$ is equivalent to eventual preservation of degree
and zeros in $[0,1]$ by $p(J_{a,b})$ for every nonzero real polynomial $p$.
If the zeros of $p$ have modulus at most $R$, a common
cutoff of optimal linear growth order in $R$ works independently of the
order of the differential operator. The same cutoff applies to arbitrary
finite compositions, uniformly on compact sets of positive Jacobi
parameters. Allowing one zero outside the interval also yields weak interlacing
of the images of consecutive powers of $x$. Beyond polynomial functions of Jacobi operators, we
characterize the relative interior of eventual interval preservers in
an eight-dimensional family of fourth-order operators. As an application,
we prove eventual strict interlacing for centered binomial samples of real
even or odd nonpolynomial entire functions of order less than two with zeros
in a vertical strip, with a uniform cutoff of optimal quadratic growth in
the ratio of strip half-width to sampling spacing.
\end{abstract}
\maketitle
\raggedbottom

\section{Introduction and main results}\label{sec:introduction}

\subsection{The eventual-preservation problem}
For a nonnegative integer $n$, let $R_n([0,1])$ denote the set of nonzero
real polynomials of degree $n$ whose zeros all lie in $[0,1]$. We say
that a linear operator $T$ on $\R[x]$ preserves $[0,1]$ in degree $n$ if
\[
 TR_n([0,1])\subseteq R_n([0,1]).
\]
We say that $T$ eventually preserves $[0,1]$, or is eventually
interval-preserving, if this inclusion holds for all $n\ge N$ for some
nonnegative integer $N$. We call such an integer $N$ a cutoff degree,
or simply a cutoff.

Borcea and Br\"and\'en classified linear preservers for circular domains
and their boundaries \cite{BBannals}. Br\"and\'en recently characterized
linear operators preserving polynomials with all zeros in an interval
\cite[Theorem~3.1(ii)]{BrandenInterval}. For inputs of a fixed degree
with zeros in a compact interval, it suffices to test polynomials whose
zeros lie at the endpoints and at most one interior point; zero outputs
and changes of degree are allowed.

Consider a differential operator
\[
 T=\sum_{j=0}^{r}Q_j(x)D_x^j,\qquad D_x=\frac{d}{dx},
\]
where $r\ge1$, the $Q_j$ are polynomials, $\deg Q_j\le j$, and
$\deg Q_r=r$. Suppose that the convex hull of the zeros of $Q_r$ is
$[0,1]$. Then the zeros of $Tf$, for $f\in R_n([0,1])$, lie in any
prescribed neighborhood of $[0,1]$ for all sufficiently large $n$
\cite[Theorem~A and Theorem~3.13]{ABS}. However, this does not imply that $T$
eventually preserves $[0,1]$.

We begin with second-order differential operators with real polynomial
coefficients that do not increase polynomial degree and whose leading
coefficients have two distinct real zeros. After an affine change of
variable sending these zeros to $0$ and $1$ and multiplication by a nonzero
scalar, each such operator has the form $J_{a,b}+c\Id$, where $\Id$ denotes
the identity operator, $c\in\R$, and $J_{a,b}$ is the Jacobi operator
\begin{equation}\label{eq:intro-J}
 J_{a,b}=x(x-1)D_x^2+((a+b)x-a)D_x,\qquad a,b\in\R.
\end{equation}

Since $\R[J_{a,b}+c\Id]=\R[J_{a,b}]$, it suffices to study polynomials
in $J_{a,b}$.

For $a,b>0$, put $w(x)=x^{a-1}(1-x)^{b-1}$. On $(0,1)$,
\[
 J_{a,b}f=-\frac{1}{w(x)}\frac{d}{dx}\left(x^a(1-x)^b f'(x)\right).
\]
If $f\in R_n([0,1])$ has $n\ge1$ simple zeros in $(0,1)$,
then $x^a(1-x)^bf'$ has $n-1$ interior zeros and vanishes
at both endpoints. Rolle's theorem gives at least $n$
interior zeros of $J_{a,b}f$. Since the coefficient of
$x^n$ in $J_{a,b}x^n$ is
$\lambda_n=n(n+a+b-1)>0$, the degree is preserved.
Approximation includes repeated and endpoint zeros.

Thus every positive integer power of $J_{a,b}$ preserves $[0,1]$ in
every positive degree. We ask whether $p(J_{a,b})$ eventually preserves
$[0,1]$ for every nonzero $p\in\R[\lambda]$.

We show in Section~\ref{sec:distinctions} that, for fixed $a,b>0$, no
uniform cutoff depending only on the order of the differential operator
exists, even when all its eigenvalues are positive. Indeed, for every
integer $d\ge2$, the fourth-order operator
\[
 (J_{a,b}-\lambda_d\Id)^2+\Id
\]
has positive eigenvalues but fails to preserve $[0,1]$ in degree $d$.

We instead obtain a uniform cutoff in terms of a bound on the moduli of
the zeros of $p$, independently of its degree.

\subsection{The main theorem and its consequences}
\begin{introtheorem}\label{thm:intro-main}
\begin{enumerate}
\item For real $a,b$, the condition $a,b>0$ is equivalent to the
following: for every nonzero $p\in\R[\lambda]$, there is a cutoff degree
$N_p$ such that
\[
 p(J_{a,b})R_n([0,1])\subseteq R_n([0,1])\qquad(n\ge N_p).
\]
\item For every compact subset $K_0$ of $(0,\infty)^2$, there is a
constant $C_{K_0}>0$ such that for every $R\ge0$, every $(a,b)\in K_0$,
and every nonzero $p\in\R[\lambda]$ whose zeros have modulus at most $R$,
the inclusion in part (1) holds whenever
\[
 n\ge\left\lceil C_{K_0}(1+R)\right\rceil.
\]
In particular, the cutoff is independent of the degree of $p$.
\item For fixed $a,b>0$ and $R\ge0$, let $N_R(a,b;R)$ be the least
positive integer for which the inclusion in part (1) holds for every
$n\ge N_R(a,b;R)$ and every nonzero $p\in\R[\lambda]$ whose zeros have
modulus at most $R$. Then
\[
 N_R(a,b;R)=\Theta(R)\qquad(R\to\infty).
\]
\item Under the hypotheses of part (2), for the same values of $n$,
$p(J_{a,b})$ maps the class of real polynomials of degree $n+1$ with at
most one zero outside $[0,1]$, counted with multiplicity, into itself.
\end{enumerate}
\end{introtheorem}

Part (1) implies finite stabilization of the minimal invariant sets studied
by Alexandersson, Br\"and\'en and Shapiro \cite{ABS}.

For a differential operator $T$, let $M_{\ge N}^T$,
when it exists, be the smallest nonempty closed
$S\subseteq\C$ such that $Tf=0$ or all zeros of $Tf$
lie in $S$ whenever $f\in\C[x]$ has $\deg f\ge N$ and all its zeros
lie in $S$.

For $a,b>0$ and nonconstant $p\in\R[\lambda]$,
put $T=p(J_{a,b})$. By
\cite[Theorems~2.2 and~3.14]{ABS},
\[
 M_{\ge N}^T\supseteq[0,1],\qquad
 \bigcap_{N\ge0}M_{\ge N}^T=[0,1].
\]
Part (1) gives
$M_{\ge N}^T=[0,1]$ for $N\ge N_p$
(Corollary~\ref{cor:minimal}).

The linear growth order is forced already by
$p(\lambda)=\lambda-R$. For
$n=\lfloor R/(2a)\rfloor$ and sufficiently large $R$,
$(J_{a,b}-R\Id)(x-1)^n$ has the additional zero
$(na-R)/(\lambda_n-R)<0$
(see \eqref{eq:interval-M-witness}).
Thus $N_R(a,b;R)>n$.
Theorem~\ref{thm:linear-cutoff} gives sharper lower bounds.
For fixed $a,b>0$, the least common cutoff for the two input classes in
parts (1) and (4), when $p$ is restricted to real-rooted polynomials, is
asymptotic to $\max\{1,2/a,2/b\}R$ as $R\to\infty$.

Theorem~\ref{thm:effective-cutoff} gives a procedure to compute a sufficient
cutoff when $a,b$ are positive real algebraic numbers and $p$ is a
nonzero polynomial with real algebraic coefficients.

The same cutoff in parts (2) and (4) works for arbitrary finite
compositions of such operators, provided that the Jacobi parameters of
every factor lie in $K_0$ and the zeros of each scalar polynomial have
modulus at most $R$. The factors need not commute.

Let two real-rooted polynomials of degrees $n$ and $n+1$, with $n\ge1$,
have zeros
\[
 \alpha_1\le\cdots\le\alpha_n,\qquad
 \beta_1\le\cdots\le\beta_{n+1},
\]
counted with multiplicity. Their zeros weakly interlace if
\[
 \beta_1\le\alpha_1\le\beta_2\le\cdots\le\alpha_n\le\beta_{n+1},
\]
and strictly interlace if all these inequalities are strict.
For $n=0$, both conditions are vacuous.

For every $t\in\R$, the polynomial $x^n(x+t)$ belongs to the class in
Theorem~\ref{thm:intro-main}(4). Hence
\[
 p(J_{a,b})[x^n(x+t)]=p(J_{a,b})x^{n+1}+t\,p(J_{a,b})x^n
\]
is real-rooted under the hypotheses of that part. The two polynomials
$p(J_{a,b})x^n$ and $p(J_{a,b})x^{n+1}$ have exact degrees $n$ and $n+1$
by part (2), so their zeros weakly interlace by Obreschkoff's theorem
\cite[Theorem~1.5]{BBweyl}. We use this result in Section~1.4.

We factor $p$ over $\R$ and work with polynomials
$f=(cx+d)g$, where $g\in R_n([0,1])$ and $c,d\in\R$
are not both zero. The cases $c=0$ and $c\ne0$
give the input classes in parts (1) and (4),
respectively.

Writing $J=J_{a,b}$, Theorem~\ref{lem:scalar} determines, for each fixed
$n\ge1$, the real shifts $\theta$ for which $J-\theta\Id$ preserves this class.
For the quadratic factors we use the path
\[
 (J-\eta\Id)^2+t\beta^2\Id,\qquad 0\le t\le1,
\]
where $\eta,\beta\in\R$. For all sufficiently large $n$, the initial operator
$(J-\eta\Id)^2$ preserves the class by the linear-factor theorem.
If preservation fails along this path, exterior estimates and compactness
give a nonreal conjugate pair approaching a multiple output zero in $[0,1]$.
Endpoint estimates, local zero counts and affine-factor
variations leave only an interior multiple output zero
not shared by the input. Varying the roots then reduces
the input, up to a nonzero scalar, to $(x-r)^{n+1}$ with
$r\in[0,1]$ or to $(cx+d)x^k(1-x)^{n-k}$ with $k=0,\ldots,n$.
Section~\ref{sec:scalar} excludes both cases for sufficiently large $n$,
and Section~\ref{sec:quantitative} gives the linear cutoff.

\subsection{Fourth-order differential operators}
Theorem~\ref{thm:intro-main} concerns polynomials in a Jacobi operator.
We now consider fourth-order differential operators that need not have
this form.

The leading coefficient alone does not determine eventual interval
preservation. For $a,b>0$, the operator $J_{a,b}^2$ preserves $[0,1]$ in
every positive degree, whereas
\[
 J_{a,b}^2+\varepsilon D_x^3
\]
fails to preserve it in every degree $n\ge3$ whenever $\varepsilon\ne0$ is
real (Section~\ref{sec:distinctions}). Both operators have the same leading
coefficient $[x(x-1)]^2$.

We seek coefficient conditions for eventual interval preservation of
operators of the form
\[
 T=A^2D_x^4+q_3(x)D_x^3+q_2(x)D_x^2+q_1(x)D_x+q_0,
\]
where $A=x(x-1)$ and the $q_j$ are real polynomials satisfying
$\deg q_j\le j$. These degree conditions ensure that $T$ does not
increase polynomial degree.

\begin{introtheorem}\label{thm:intro-fourth}
For $i=0,1$, put $\gamma_i=q_3'(i)$ and $\delta_i=q_2(i)$.
\begin{enumerate}
\item If $T$ eventually preserves $[0,1]$, then $q_3(0)=q_3(1)=0$ and
\[
 \gamma_i\ge0,\qquad \delta_i\ge0,\qquad \gamma_i^2\ge4\delta_i
 \qquad(i=0,1).
\]
\item Conversely, if $q_3(0)=q_3(1)=0$ and
\[
 \gamma_i>0,\qquad \delta_i>0,\qquad \gamma_i^2>4\delta_i
 \qquad(i=0,1),
\]
then $T$ eventually preserves $[0,1]$. A common cutoff works on every
compact subset of this strict coefficient region.
\item Within the eight-dimensional affine space defined by
$q_3(0)=q_3(1)=0$, the conditions in part (2) describe precisely the relative
interior of the set of eventually interval-preserving operators.
\end{enumerate}
\end{introtheorem}

The necessary conditions in part (1) are obtained by applying $T$ to
$(x-1)^n$ near $0$ and to $x^n$ near $1$. After establishing
$q_3(0)=q_3(1)=0$, we remove the factors $(x-1)^{n-4}$ and $x^{n-4}$,
respectively. Substituting $x=y/n$ at $0$ and $x=1-y/n$ at $1$, and
dividing by $n^2$, we obtain the limiting quadratics
\[
 y^2-\gamma_i y+\delta_i,\qquad i=0,1.
\]
The inequalities in part (1) are precisely the conditions for each
quadratic to have two nonnegative real zeros.

For sufficiency, we use continuation and apply
the symbol criterion of Borcea and Br\"and\'en
\cite[Theorem~1.3]{BBweyl} to the endpoint limits
$y^2D_y^4+\gamma_i yD_y^3+\delta_iD_y^2$.
The endpoint estimates and local zero counts
exclude a nonreal pair approaching either endpoint.

Under the strict conditions in part (2), no further restrictions on $q_1$
and $q_0$ are needed beyond their degree bounds. For example, for $a,b>0$ and every real
$\varepsilon$, the operator $J_{a,b}^2+\varepsilon D_x$ eventually
preserves $[0,1]$ (Corollary~\ref{cor:coefficient-perturbation}).

Proposition~\ref{prop:irreducible-recovery} gives an eventually
interval-preserving operator that cannot be written as a polynomial in
any differential operator of lower positive order with polynomial coefficients.

On the boundary of the coefficient region in part (1), the endpoint data
alone do not determine eventual interval preservation. For example,
$A^2D_x^4$ is eventually interval-preserving, whereas
$A^2D_x^4+\varepsilon D_x$ is not for any $\varepsilon>0$, although both
operators have the same endpoint data (Section~\ref{sec:mixed}).
A complete classification of the boundary is left open.

\subsection{Centered binomial samples}
We use the interlacing result of Section~1.2 to study centered binomial
samples of entire functions.

Let $H$ be a nonzero entire function that is real-valued on $\R$ and
either even or odd. For $\delta>0$ and an integer $d\ge0$, define
\[
 B_{d,\delta}[H](z)=\sum_{j=0}^d\binom dj
 H\!\left(\delta\left(j-\frac d2\right)\right)z^j.
\]
We call $d$ the sampling degree, even when the coefficient of $z^d$ vanishes.

We compare sampling degrees $2n+1$ and $2n+3$.

By symmetry and antisymmetry, $B_{2n+1,\delta}[H]$ is divisible by $z+1$
when $H$ is even and by $z-1$ when $H$ is odd. After division by this factor
and multiplication by $z^{-n}$, the resulting Laurent polynomial is
invariant under $z\mapsto z^{-1}$.

We therefore define the quotient polynomial $C_{n,\delta}(H)$ in the
variable $X=z+z^{-1}$ by
\[
 B_{2n+1,\delta}[H](z)=
 \begin{cases}
 z^n(z+1)C_{n,\delta}(H)(X),&H\text{ even},\\
 z^n(z-1)C_{n,\delta}(H)(X),&H\text{ odd}.
 \end{cases}
\]
The degree of a nonzero quotient polynomial is at most $n$. Each zero
in $(-2,2)$ corresponds to a conjugate pair of zeros of the sample on
the unit circle, distinct from the zero removed above.

The companion paper \cite{JinSharpSamples} determines the sharp strip
half-widths, in terms of the sampling spacing, that guarantee interlacing
of these quotient polynomials in every positive degree. Here we allow
arbitrary strip widths and determine how large the degree must be for
interlacing to hold.

\begin{introtheorem}\label{thm:intro-sampling}
There is an absolute constant $C_*\ge4$ with the following property.
Let $H$ be a nonpolynomial real entire function of order less than two,
either even or odd, whose zeros lie in
\[
 |\operatorname{Re}u|\le\sigma,\qquad\sigma\ge0.
\]
For $\delta>0$, put $W=\sigma/\delta$. If
\[
 n\ge\left\lceil C_*(1+W^2)\right\rceil,
\]
then the following hold:
\begin{enumerate}
\item The polynomials $C_{n,\delta}(H)$ and $C_{n+1,\delta}(H)$ have
degrees exactly $n$ and $n+1$, respectively.
\item All their zeros are simple and lie in $(-2,2)$.
\item Their zeros strictly interlace.
\end{enumerate}
For nonzero real polynomials $H$ satisfying the same parity and strip
conditions, the same bound gives exact degrees $n$ and $n+1$, zeros
in $[-2,2]$, and weak interlacing.

For fixed $W\ge0$, let $N_{\min}(W)$ be the least nonnegative integer
$N$ such that (1)--(3) hold for every $n\ge N$, every $\delta>0$,
and every nonpolynomial $H$ as above with $\sigma=W\delta$. Then
\[
 N_{\min}(W)=\Theta(W^2)\qquad(W\to\infty).
\]
\end{introtheorem}

The constant $C_*$ is computable by Theorem~\ref{thm:effective-cutoff}
and the construction in Section~6.3; we do not evaluate a numerical value here.

By replacing $H(u)$ with $H(\delta u)$, we may assume unit spacing and
zeros in $|\operatorname{Re}u|\le W$. For odd sampling degrees, the
sample points are half-integers. Write
$H(u)=h(u^2)$ in the even case and
$H(u)=uh(u^2)$ in the odd case, where $h$ is entire.
Take $J=J_{3/2,1/2}$ and $J=J_{1/2,3/2}$,
respectively.
The Jacobi eigenpolynomial of degree $j$ has eigenvalue $j(j+1)$ under
$J$ \cite[Chapter~IV]{SzegoOrthogonal}. Thus the eigenvalues of
$J+\tfrac14\Id$ are $(j+\tfrac12)^2$, which for $0\le j\le n$ are
the squares of the positive sample points in degree $2n+1$.
The Taylor series of any real entire function can be evaluated at
$J_{a,b}$ or any real scalar shift of it, since the series converges in
operator norm on each finite-dimensional space of polynomials of
bounded degree. The quotient identities in
\cite[Section~2, Lemma~2.1]{JinSharpSamples} give
\[
 C_{n,1}(H)(4x-2)=
 \begin{cases}
 4^n h(J+\tfrac14\Id)x^n,&H\text{ even},\\
 4^n(n+\tfrac12)h(J+\tfrac14\Id)x^n,&H\text{ odd}.
 \end{cases}
\]
This reduces the interlacing problem to the images of $x^n$ and $x^{n+1}$
under the same operator.

Since $h$ has order less than one, its Hadamard product has genus zero.
Each nonzero zero pair $\pm\rho$ of $H$ gives, up to a nonzero scalar,
the operator factor
\[
 J+(\tfrac14-\rho^2)\Id.
\]
The strip condition bounds $|\operatorname{Re}\rho|$, but not
$|\rho^2-\tfrac14|$. We apply Theorem~\ref{thm:intro-main} to the factors
arising from the origin, real zeros, and nonreal quartets with
$(\operatorname{Im}\rho)^2<2W^2$, grouping conjugate factors together.
Corollary~\ref{cor:positive-factors} treats purely imaginary zeros, and
Proposition~\ref{prop:remote-quartet} gives a bound independent of the
imaginary parts for the remaining quartets. Together these results give
a common cutoff of order $1+W^2$. Composition and passage to the limit
in the Hadamard product yield weak interlacing.

If $H$ is not a polynomial, it has infinitely many zeros with unbounded
imaginary parts. We vary the imaginary parts of pairs or quartets of zeros
with large absolute imaginary parts while keeping their real parts fixed. The derivatives of the
resulting operator families, together with the identity, span a space
containing $J$ on polynomials of degree at most $n+1$. In Section~6.3,
we use this fact to exclude multiple zeros, endpoint zeros and common
zeros of the two image polynomials. This gives strict interlacing.

The quadratic growth order is optimal. At unit spacing, for sufficiently
large $W$, the polynomial $H(u)=u^2-W^2$ fails to give weak interlacing at
$n=\lfloor4W^2\rfloor-2$. This failure persists for the nonpolynomial
function $(u^2-W^2)\cosh(\epsilon u)$ when $\epsilon>0$ is sufficiently
small (Corollary~\ref{cor:quadratic-order}).

The entire completions of Dedekind zeta functions,
including the case of the Riemann zeta function,
and their derivatives have all zeros in
$|\operatorname{Re}u|\le1/2$ after centering at $1/2$.
Corollary~\ref{cor:dedekind-uniform} therefore gives
the cutoff
\[
 n\ge\left\lceil C_*
 \left(1+\frac{1}{4\delta^2}\right)\right\rceil,
\]
uniformly over all number fields and derivative orders.

At unit spacing, the odd-degree samples use integer arguments
of the completed zeta functions and their derivatives.
The uniform all-degree guarantee of \cite{JinSharpSamples}
requires the sharp strip bound; here every $\delta>0$ is allowed
with the indicated cutoff.

\subsection{Relation to prior work}
The classification of stability-preserving differential operators was
established by Borcea and Br\"and\'en \cite{BBweyl}. Leake's interval theorem for binary forms
\cite[Theorem~7.8]{Leake} requires that real-rooted
forms in the whole degree space have real-rooted
or zero images, and that inputs with zeros in the
prescribed interval have nonzero images.

Alexandersson, Br\"and\'en and Shapiro \cite[Problem~1.3]{ABS} formulate
the inverse problem of determining the closed invariant sets of a
differential operator. For a nondegenerate operator $T=Q_rD_x^r+Q_{r-1}D_x^{r-1}$ with
nonconstant $Q_r$, \cite[Proposition~3.15]{ABS} identifies the convex hull
of the zeros of $Q_r$ as the minimal invariant set in degrees at least
$N$, for every $N\ge0$, provided that $Q_{r-1}/Q_r$ is a sum of terms
$c/(x-\xi)$ with $Q_r(\xi)=0$ and $c\ge0$.

For unbounded closed sets, they show that eventual invariance implies
invariance in every degree, allowing zero outputs and degree loss
\cite[Theorem~2.2(2)]{ABS}. For invariant sets in a fixed degree, see
\cite{AHS}.

For $a,b>0$, Bates and Yoshida \cite[Theorem~27]{BatesYoshida} show that
$J_{a,b}+c\Id$ preserves real-rootedness in every degree, allowing zero
outputs, if and only if $0\le c\le ab$. In contrast,
Theorem~\ref{thm:intro-main} gives eventual interval preservation for
every real $c$, and more generally for every nonzero polynomial in $J_{a,b}$.

For an integer $d\ge1$ and a nonzero real polynomial
$p$ with zeros in $[-(d+1),d(d+1)]$,
Chasse, Forg\'acs and Piotrowski
\cite[Theorem~4]{CFP} prove that
\[
 p(J_{1,1})\prod_{j=0}^{d-1}
 (J_{1,1}-j(j+1)\Id)
\]
preserves real-rootedness. The additional factors
annihilate all polynomials of degree less than $d$.
Our result requires no such factors.

For arbitrary real $a,b$, Proposition~\ref{prop:commutant} identifies
$\R[J_{a,b}]$ with the algebra of all finite-order differential operators
with real polynomial coefficients that commute with $J_{a,b}$:
\begin{equation}\label{eq:intro-commutant}
 \{T:TJ_{a,b}=J_{a,b}T\}=\R[J_{a,b}].
\end{equation}
Thus, for $a,b>0$, Theorem~\ref{thm:intro-main} applies to every nonzero
operator in this algebra. When $a,b>0$, the shifted Jacobi
polynomials form a basis with distinct eigenvalues. A commuting operator
has these polynomials as eigenfunctions, so in this parameter range
\eqref{eq:intro-commutant} also follows from Miranian's theorem
\cite{MiranianClassicalOperators}. For related results on nonreal-zero
counts and real-rooted eigenpolynomials, see \cite{Bunton} and
\cite{BrandenShapiro}, respectively.

For every positive measure with infinite support and finite moments
of all orders, Dur\'an \cite[Theorem~3.3 and the proof of Corollary~3.4]{DuranLinearCombinations}
obtains a sequence of orthogonal polynomials $p_j$ by multiplying the
monic orthogonal polynomials by positive constants. For this sequence,
every fixed linear combination
\[
 \sum_{j=0}^K\gamma_j p_{n-j}
\]
with real coefficients, $\gamma_0=1$ and $\gamma_K\ne0$, has simple real
zeros for all sufficiently large $n$. In our setting, the input ranges
over all real polynomials whose zeros lie in $[0,1]$, and the cutoff is
uniform over polynomials $p$ whose zeros have modulus at most $R$.

The proofs of Theorems~\ref{thm:main}, \ref{thm:iff},
\ref{thm:linear-cutoff} and \ref{thm:coefficient-criterion} do not use
results from the companion paper \cite{JinSharpSamples}. That paper is
used for the strict interlacing assertion following
Corollary~\ref{cor:positive-factors} and in
Section~\ref{sec:sampling-application}.

\subsection{Organization of the paper}
Sections~\ref{sec:background}--\ref{sec:consequences}
prove the Jacobi preservation and quantitative results.
Section~\ref{sec:mixed} treats general fourth-order
operators, Section~\ref{sec:sampling-application}
the sampling application, and Section~\ref{sec:relation}
open questions.

\section{Jacobi operators and the main theorems}\label{sec:background}
Throughout the paper,
\[
 I=[0,1].
\]
Write $Z(f)$ for the zero set of a nonzero polynomial $f$. In sums, products and counts,
repeat each zero according to its multiplicity. A labelled zero is one such occurrence. We write
$\operatorname{ord}_\xi f$ for the order of vanishing at $\xi$.
On $(0,1)$ we also use $x^k(1-x)^\ell$ with real exponents
$k,\ell\in\{0\}\cup[1,\infty)$. For $t\in\R$ and $j\ge0$,
let $(t)_j$ denote the falling factorial:
\[
 (t)_0=1,\qquad (t)_j=t(t-1)\cdots(t-j+1)\quad(j\ge1).
\]

\subsection{Jacobi operators and eventual preservation}

For $a,b>0$, let
\[
 w_{a,b}(x)=x^{a-1}(1-x)^{b-1}.
\]
The operator in \eqref{eq:intro-J} has the Sturm--Liouville form
\begin{equation}\label{eq:sturm-liouville}
 J_{a,b}f=-\frac{1}{w_{a,b}}\frac{\dd}{\dd x}
 \left(x^a(1-x)^b f'\right).
\end{equation}
The eigenvalue of $P_n^{(b-1,a-1)}(2x-1)$ is $\lambda_n=n(n+a+b-1)$.
Positivity of $a,b$ makes the weight integrable and $x^a(1-x)^b$
zero at both endpoints.

A finite-order differential operator
\[
 T=\sum_{j=0}^r Q_j(x)D_x^j
\]
is called exactly solvable if \(\deg Q_j\le j\) for every \(j\) and equality
holds for at least one $j$, possibly $j=0$. For operators of positive order
this is the condition that the Fuchs index $h=\max_j(\deg Q_j-j)$ be zero
\cite[Definition~1.4]{ABS}. The operator is nondegenerate if $\deg Q_r-r=h$.
In \cite[Eq.~(2)]{BrandenShapiro} equality is
required for some $j\ge1$.
Equivalently, $T$ preserves each space $\R_{\le d}[x]$ of polynomials of
degree at most $d$, and the coefficient of $x^d$ in $T(x^d)$ is nonzero
for all sufficiently large $d$. Write $[x^k]Q$ for the coefficient of $x^k$ in $Q$.
If $h>0$, the coefficient of $x^{n+h}$ in $T(x^n)$ is
$\sum_j([x^{j+h}]Q_j)(n)_j$, a nonzero polynomial in $n$
by linear independence of the falling factorials.
If $h\le0$, the coefficient of $x^n$ is $\sum_j([x^j]Q_j)(n)_j$. It is eventually nonzero exactly when $\deg Q_j=j$ for some $j$. Every $p(J_{a,b})$ with $p\ne0$ is
exactly solvable.

\subsection{Polynomials with at most one zero outside the interval}\label{sec:main}
Put $s=a+b$ and write
\[
 J=J_{a,b}=A(x)D_x^2+B(x)D_x,\qquad
 A(x)=x(x-1),\qquad B(x)=sx-a.
\]
The coefficient of $x^j$ in $J(x^j)$ is $\lambda_j=j(j+s-1)$.
More generally, a linear operator $L$ preserves the polynomial flag if
\[
 L(\R_{\le d}[x])\subseteq\R_{\le d}[x]
 \qquad(d\ge0).
\]
For an operator defined on $\R_{\le m+1}[x]$, we require these inclusions for $0\le d\le m+1$.
The diagonal entry in degree $d$ is the coefficient of $x^d$ in $L(x^d)$.  For a family $L_t$,
continuity means that the matrix entries in the monomial basis are continuous
functions of $t$.

Fix an integer $m\ge0$.  We abbreviate $R_n([0,1])$ to $R_n$.  For a
nonzero $f\in\R_{\le m+1}[x]$, write
\[
 f^{\mathrm h}(X,Y)=Y^{m+1}f(X/Y)
\]
for its degree-$(m+1)$ homogenization.  We identify the real projective line
$\RP^1$ with $\R\cup\{\infty\}$, regard $I=[0,1]$ as a closed subset
of $\RP^1$, and treat $\infty$ as exterior to $I$.

\begin{definition}[Polynomials with at most one zero outside the interval]\label{def:projective-class}
Let $E_{m+1}$ be the set of projective classes $[f^{\mathrm h}]$
whose $m+1$ projective zeros are all real and of which at most one
lies outside $I$, counted with multiplicity. Every affine representative
has degree $m+1$ or $m$. In the latter case, all its finite zeros lie
in $I$ and its remaining projective zero is a simple zero at infinity.
We write $f\in E_{m+1}$ when the class of its degree-$(m+1)$ homogenization belongs to
$E_{m+1}$. Statements about $\deg f$ refer to the affine representative.
\end{definition}
If $L$ preserves the polynomial flag and its diagonal entries in degrees $m$ and
$m+1$ are nonzero, then for each $[f^{\mathrm h}]\in E_{m+1}$ the
projective class $[(Lf)^{\mathrm h}]$ is well defined: apply $L$ to an affine
representative and homogenize the nonzero output to degree $m+1$.
When the homogenizing degree is clear, we abbreviate $[f^{\mathrm h}]$ to $[f]$.

A flag-preserving operator preserving $E_{m+1}$ sends $R_m$ into $R_m$,
since the degree cannot increase or fall below $m$. Write
$[T,x]f=T(xf)-xTf$.

Choosing $m$ zeros in $I$ and one zero in $\RP^1$ parametrizes
$E_{m+1}$.  The associated projective class of homogeneous polynomials
depends continuously on these choices, so $E_{m+1}$ is a continuous
image of the compact space $I^m\times\RP^1$ and is compact.
Every representative of degree $m+1$ has the form $(x-\beta)g$,
with $g\in R_m$ and $\beta\in\R$; if an exterior root exists,
it is chosen as $\beta$.

\begin{lemma}[Compactness at the boundary of a preservation interval]\label{lem:projective-boundary}
Fix $m$. Let $L_t$, $0\le t\le1$, be a continuous family of real linear operators on $\R_{\le m+1}[x]$ in the sense above. Assume that every $L_t$ preserves the polynomial flag and that its diagonal entries in degrees $m$ and $m+1$ never vanish. Suppose $L_0$ preserves $E_{m+1}$ and that, whenever $L_t$ fails to preserve $E_{m+1}$, $L_tf$ has a nonreal zero for some $f\in E_{m+1}$ of degree $m+1$.

If the path fails to preserve at some parameter, then there exist $t_*\in[0,1]$, an input $f_*\in E_{m+1}$, a point $\xi\in I$, and sequences $t_j\to t_*$ and $f_j\in E_{m+1}$ with $\deg f_j=m+1$ such that $L_{t_*}$ preserves $E_{m+1}$, every $L_{t_j}f_j$ has a nonreal conjugate pair, and that pair converges to the multiple real zero $\xi$ of $L_{t_*}f_*$. The projective classes of $f_j$ converge to the class of $f_*$.
\end{lemma}
\begin{proof}
The diagonal assumptions make the projective action continuous on
$[0,1]\times E_{m+1}$. The preserving parameters form a closed set
whose component containing zero is $[0,t_*]$ with $t_*<1$. Choose
nonpreserving $t_j\downarrow t_*$ and degree-$(m+1)$ witnesses $f_j$
as in the hypothesis. By compactness pass to $f_j\to f_*$ projectively.
In an affine chart obtained by omitting a real point outside the limiting
zero set, ordinary root continuity gives convergence of the projective
roots of the outputs as multisets. A subsequence
of the nonreal pairs therefore coalesces at a multiple real root of
$L_{t_*}f_*$. Every root outside $I$, including infinity, is simple
in $E_{m+1}$, so this root lies in $I$.
\end{proof}

Below $t_*$ denotes the right endpoint of the initial interval
of preservation.

\begin{theorem}[Uniform eventual preservation for polynomial functions of Jacobi operators]\label{thm:main}
Let $K_0$ be a compact subset of $(0,\infty)^2$ and let $R\ge0$. There is an integer
$N=N(K_0,R)$ such that, for every $(a,b)\in K_0$, every nonzero
$p\in\R[\lambda]$ whose zeros lie in $\{|\lambda|\le R\}$, and every
integer $m\ge N$, the operator $p(J_{a,b})$ preserves
$E_{m+1}$. In particular,
\[
 f\in R_m\quad\Longrightarrow\quad p(J_{a,b})f\in R_m.
\]
The cutoff $N$ is independent of the degree of $p$ and the multiplicities
of its zeros.  In particular, the same cutoff applies to every positive
integer power $p(J_{a,b})^q$.
\end{theorem}

Theorems~\ref{thm:linear-cutoff} and~\ref{thm:effective-cutoff} give
a linear bound in $1+R$ and a procedure to compute a sufficient constant
on compact rectangles with real algebraic endpoints.

\begin{theorem}[Exact parameter range]\label{thm:iff}
For real $a,b$, the following are equivalent:
\begin{enumerate}
\item $a>0$ and $b>0$;
\item every nonzero $p\in\R[\lambda]$ has a cutoff $N_p$ such that $p(J_{a,b})$ sends every $f\in R_n$ to a polynomial in $R_n$ for all $n\ge N_p$.
\end{enumerate}
\end{theorem}

\subsection{Continuation tools}\label{sec:pencils}

\begin{lemma}[Real-rooted pencils and monotonicity]\label{lem:proper-position}
Let $P,Q\in\R[x]$ be linearly independent and suppose that every nontrivial
real linear combination of $P$ and $Q$ is real-rooted.  After cancelling their
greatest common divisor, write the coprime pair as $P_0,Q_0$.  Their zeros are
simple and alternate on the real line, and $Q_0/P_0$ is strictly monotone on every component of
$\R\setminus Z(P_0)$.  If $\deg Q_0=\deg P_0+1$ and the coefficient of $x$ in
the polynomial part of $Q_0/P_0$ is positive, then $(Q_0/P_0)'$ is positive wherever it is defined, and every finite pole has negative residue.
\end{lemma}
\begin{proof}
The coprime pair $P_0,Q_0$ still generates a real-rooted pencil, so its
zeros alternate by Obreschkoff's theorem \cite[Theorem~1.5]{BBweyl}.
Coprimality then gives simplicity. If the Wronskian $P_0Q_0'-P_0'Q_0$ vanished at a real point $\xi$,
some nontrivial combination would have a multiple zero there. Perturbing
it by $uP_0$ and $uQ_0$ in Lemma~\ref{lem:tangent} contradicts
coprimality. Thus the reduced Wronskian has constant nonzero sign, and
\[
 \left(\frac{Q_0}{P_0}\right)'=\frac{P_0Q_0'-P_0'Q_0}{P_0^2}\qquad(P_0(x)\ne0).
\]
This gives strict monotonicity between poles. If the polynomial part
is linear with positive slope, the derivative is positive by its limit
at infinity. At a pole $r$ of residue $c\ne0$,
$(x-r)^2(Q_0/P_0)'\to-c$, so $c<0$.
\end{proof}

\begin{lemma}[Two-sided perturbation at a multiple zero]\label{lem:tangent}
Let $P,Q\in\R[x]$ with $P\ne0$, let $\xi\in\R$ be a multiple zero of $P$, and assume that
$P+uQ$ is real-rooted for all sufficiently small $u$ of either sign. Then $Q(\xi)=0$. The
same conclusion holds at infinity for the homogenizations of $P$ and $Q$ to any common
degree at least $\max(\deg P,\deg Q)$.
\end{lemma}
\begin{proof}
Write $P(x)=(x-\xi)^r H(x)$ with $r\ge2$ and $H(\xi)\ne0$.  If $Q(\xi)\ne0$, set $x=\xi+|u|^{1/r}z$.  For each sign of $u$, the polynomials $|u|^{-1}(P+uQ)(\xi+|u|^{1/r}z)$ converge locally
uniformly to the corresponding binomial below.
\[
 H(\xi)z^r\pm Q(\xi).
\]
For one sign the limiting binomial has a nonreal zero. Rouch\'e's
theorem gives a nonreal zero for small $u$ of that sign, a contradiction.
At infinity apply the argument to the reciprocal polynomials in the
common projective degree.
\end{proof}

\paragraph{Exterior zeros.}
Let $T$ preserve the polynomial flag with nonzero diagonal entries of
the same sign in degrees $m,m+1$. For $g\in R_m$ with simple interior
zeros put $P=Tg$, $Q=T(xg)$. Suppose that for every such $g$,
\[
 P(x)\ne0\quad(x\in\R\setminus(0,1)),\qquad
 Q(0)/P(0)<0,\qquad Q(1)/P(1)>1.
\]
If every degree-$(m+1)$ input in $E_{m+1}$ has real-rooted image,
then $T$ preserves $E_{m+1}$. Indeed, each $Q-\beta P$ is real-rooted,
and so is $P$ by passage to the limit. By Lemma~\ref{lem:proper-position}
the reduced quotient $Q/P$ has positive derivative on both exterior
intervals, since its linear coefficient at infinity is positive.
The endpoint inequalities give $Q/P<0$ on
$(-\infty,0)$ and $Q/P>1$ on $(1,\infty)$. Thus $Q/P=\beta$ has at most one solution outside $I$, and any such
solution is simple. Approximation by
simple interior roots gives the result for all $g\in R_m$, since neither
degree drops.

\paragraph{Varying one root.}
Suppose a real linear operator $T$ preserves $E_{m+1}$ and $Tf$ has a multiple real zero $\xi$.
Write $f=(cx+d)g$, $g\in R_m$.
For small real $u$, both $f+ug$ and $f+uxg$
belong to $E_{m+1}$. Lemma~\ref{lem:tangent} gives
\[
 Tg(\xi)=T(xg)(\xi)=0,
\]
also when $c=0$ (a zero at infinity). For a labelled interior root $r$, put $g_r=g/(x-r)$.
Moving $r$ to $r+u$ replaces $f$ by
$f-u(cx+d)g_r$. Lemma~\ref{lem:tangent} gives
\[
 0=T((cx+d)g_r)(\xi)=cTg(\xi)+(cr+d)Tg_r(\xi).
\]
Suppose $Tg_r(\xi)\ne0$ for every admissible decomposition
$f=(cx+d)g$ and every labelled interior root $r$ of $g$.
The preceding identity then gives $cr+d=0$.

If the affine factor accounts for an exterior zero or infinity,
this excludes interior roots of $g$. If all roots lie in $I$
and one root $r$ is interior, choose any other root occurrence
as the affine factor, leaving $r$ in $g$. The root of that
factor must also equal $r$. Thus either $f$ is a pure power
or $g$ is proportional to $x^k(1-x)^{m-k}$.
\section{Proof of eventual preservation}\label{sec:scalar}
We treat the real linear and irreducible quadratic factors of $p$ in turn.

\subsection{Linear factors}
Let $a,b>0$ and recall that $s=a+b$. For real $m\ge1$ and $0\le k\le m$, put $\ell=m-k$ and define $\tau_{m,k}$
by \eqref{eq:tau}. For integer $m$, define $\tau_m^*$ by the minimum below,
taken over integer $k$.
\begin{align}
 \tau_{m,k}&=m(m+s-1)-(2m+s)\left\{\frac{k(k+a-1)}{2k+a}
                 +\frac{\ell(\ell+b-1)}{2\ell+b}\right\},\label{eq:tau}\\
 \tau_m^*&=\min_{k\in\{0,\ldots,m\}}\tau_{m,k}.
\end{align}
Theorem~\ref{lem:scalar} below identifies $\tau_m^*$ as the largest
shift preserving $E_{m+1}$.

\begin{lemma}[Linear growth of $\tau_m^*$]\label{lem:margin}
For fixed $a,b>0$,
\[
 \frac{\tau_m^*}{m}\longrightarrow \min\{1,a/2,b/2\}>0.
\]
Moreover, uniformly on compact subsets of $(0,\infty)^2$,
\[
 \tau_{m,k}\ge m\min\{1,a/2,b/2\}-O(1)
\]
for all real $m\ge1$ and $0\le k\le m$.
\end{lemma}
\begin{proof}
Long division in \eqref{eq:tau} gives the exact identity
\begin{equation}\label{eq:taurewrite}
 \tau_{m,k}=m-\frac{s(s-4)}4+\frac{2m+s}{4}
 \left\{\frac{a(a-2)}{2k+a}+\frac{b(b-2)}{2(m-k)+b}\right\}.
\end{equation}
If $k\le m/2$, the second fraction is $O(m^{-1})$,
while
\[
 \frac{a(a-2)}{2k+a}\ge\min\{0,a-2\}.
\]
Hence $\tau_{m,k}\ge m\min\{1,a/2\}-O(1)$.
By reflection,
\[
 \tau_{m,k}\ge m\min\{1,a/2,b/2\}-O(1)
 \qquad(0\le k\le m).
\]
The error is uniform on compact sets of positive
Jacobi parameters. For integer $m$, the choices
$k=0,m,\lfloor m/2\rfloor$ in
\eqref{eq:taurewrite} give the matching upper bound.
\end{proof}

\begin{theorem}[Exact preservation range for linear factors]\label{lem:scalar}
Let $a,b>0$, let $m\ge1$ be an integer and let $\eta\in\R$. Then
\[
 (J-\eta\Id)E_{m+1}\subseteq E_{m+1}
 \quad\Longleftrightarrow\quad \eta\le\tau_m^*.
\]
If $\eta\le\tau_m^*$ and $g\in R_m$ has all its zeros in $(0,1)$,
then so does $(J-\eta\Id)g$.
If $\tau_m^*<\eta<\lambda_m$, there exists $f\in E_{m+1}$ of degree
$m+1$ such that $(J-\eta\Id)f$ has a nonreal zero.
Consequently, for $R\ge0$, the inclusion $p(J)E_{m+1}\subseteq E_{m+1}$
holds for every nonzero real polynomial $p$ whose zeros lie in $[-R,R]$
if and only if $R\le\tau_m^*$.
\end{theorem}
Preservation for degree-$(m+1)$ inputs in $E_{m+1}$ when $\eta\le\tau_m^*$
and failure just above $\tau_m^*$ were proved in \cite{JinSharpSamples}
(\href{https://arxiv.org/abs/2608.08714v2}{version~2}, Theorem~3.2).
We give a proof for $E_{m+1}$ and determine the full range of shifts.
\begin{proof}
For monic $g\in R_m$ with roots $r_1,\ldots,r_m$, put
$\Delta=x(1-x)$ and $C_g=[J,x]g=2Ag'+Bg$. Then
\[
 H=-\frac{C_g}{2\Delta g}
 =\sum_{i=1}^m\frac1{x-r_i}+\frac a{2x}-\frac b{2(1-x)}.
\]
We have $H'<0$ on $(0,1)\setminus Z(g)$. At a zero $\xi$ of $H$,
$g'/g=B/(2\Delta)$ and $g''/g=(g'/g)^2+(g'/g)'$ give
\[
 \frac{Jg(\xi)}{g(\xi)}
 =\Delta(\xi)\sum_{i=1}^m\frac1{(\xi-r_i)^2}
   +\frac{B(\xi)^2}{4\Delta(\xi)}>0.
\]
Let $\eta_0$ be the infimum of these values over all such pairs $(g,\xi)$.
For $g$ proportional to $x^k(1-x)^\ell$, where $k,\ell$ are nonnegative
integers with $k+\ell=m$, we have
\[
 \frac{C_g}{g}=(2m+s)x-2k-a,\qquad
 \frac{Jg}{g}=\lambda_m-\frac{k(k+a-1)}x
                         -\frac{\ell(\ell+b-1)}{1-x}.
\]
At $\xi=(2k+a)/(2m+s)$ these give $C_g(\xi)=0$ and
$Jg(\xi)/g(\xi)=\tau_{m,k}$. Since $B(0)=-a$ and $B(1)=b$, boundedness of the
expression for $Jg(\xi)/g(\xi)$ keeps $\xi$ away
from the endpoints and then from the roots of $g$.
Thus the infimum is attained by compactness, and $0<\eta_0\le\tau_m^*$. Since
$\tau_{m,0}=am(m+1)/(2m+b)$ and $\tau_{m,m}=bm(m+1)/(2m+a)$, we have
\begin{equation}\label{eq:scalar-bound}
 \tau_m^*<m\min\{a,b\}<\lambda_m<\lambda_{m+1}.
\end{equation}

Put $L=J-\eta\Id$, $P=Lg$ and $Q=L(xg)=xP+C_g$.
Suppose $\eta<\eta_0$ and $g$ has simple interior roots. Since $H$
decreases from $+\infty$ to $-\infty$ in each gap between the roots
and the endpoints, $C_g$ has $m+1$ simple interior zeros. At these
zeros $P/g>0$, so the signs of $P$ alternate and its $m$ simple
interior zeros interlace those of $C_g$. The leading coefficients of $P$ and $C_g$ are
$\lambda_m-\eta>0$ and $2m+s>0$.
Strict interlacing gives negative residues for $C_g/P$.
Hence $Q/P=x+C_g/P$ increases from $-\infty$ to $+\infty$
on each component of $\R\setminus Z(P)$,
so $Q-\beta P$ is real-rooted for every $\beta\in\R$.

For $h\in R_m$ with $h(0)\ne0$,
\[
 \frac{Lh(0)}{h(0)}=a\sum_{r\in Z(h)}r^{-1}-\eta
 \ge ma-\eta>0
 \qquad(\eta\le\tau_m^*),
\]
where roots are counted with multiplicity. The reflected inequality
holds at one. For simple interior $g$, we also have
$C_g(0)/g(0)=-a$ and $C_g(1)/g(1)=b$.
The proof in the exterior-zero paragraph after Lemma~\ref{lem:tangent}
gives preservation of $E_{m+1}$ for $\eta<\eta_0$, first for simple
interior $g$ and then by approximation. Continuity gives preservation
also for $\eta=\eta_0$.

Take a minimizing pair $(g,\xi)$ and set $\eta=\eta_0$.
Then $P(\xi)=Q(\xi)=0$ and
$C_g'(\xi)/g(\xi)=-2\Delta(\xi)H'(\xi)>0$.
Choose real $c,d$, not both zero, with $cQ'(\xi)+dP'(\xi)=0$.
The input $f=(cx+d)g$ gives a multiple zero of
$Lf=(cx+d)P+cC_g$ at $\xi$. If $f(\xi)=0$, then $c\xi+d=0$
and $(Lf)'(\xi)=cC_g'(\xi)\ne0$, a contradiction.
For any decomposition of this same $f$ as $(cx+d)g$ with $g\in R_m$, the
affine-factor variations after Lemma~\ref{lem:tangent} give
$Lg(\xi)=L(xg)(\xi)=0$. If $h=g/(x-r)$ for an interior root
$r$ also satisfies $Lh(\xi)=0$, these equations give
$L(xh)(\xi)=L(x^2h)(\xi)=0$, contradicting
$L((x-\xi)^2h)(\xi)=2A(\xi)h(\xi)\ne0$.
The root variation there therefore leaves either $f$ proportional to
$(x-r)^{m+1}$ with $r\in I$ or $g$ proportional to $x^k(1-x)^{m-k}$.
In the first case,
\[
 L[(x-r)^{m+1}]=(x-r)^{m-1}
 \{m(m+1)A+(m+1)B(x-r)-\eta_0(x-r)^2\}.
\]
The quadratic in $x-r$ has positive leading coefficient
$\lambda_{m+1}-\eta_0$ and constant term $m(m+1)r(r-1)\le0$.
It has no multiple root away from $r$, contrary to $f(\xi)\ne0$.
In the other case $\eta_0=\tau_{m,k}\ge\tau_m^*$. This proves
$\eta_0=\tau_m^*$ and sufficiency. For $\eta\le\tau_m^*$,
the endpoint identities show that $Lg$ has no endpoint zero if $g$
has none.

For necessity, if $\eta\ge\lambda_m$, then
\[
 Lx^m=x^{m-1}\{(\lambda_m-\eta)x-m(m+a-1)\}.
\]
At equality the output has two projective zeros at infinity, and
for $\eta>\lambda_m$ it has a negative zero in addition to infinity.
In either case preservation fails. Now suppose
$\tau_m^*<\eta<\lambda_m$ and take $g=x^k(1-x)^{m-k}$ with
$\tau_{m,k}=\tau_m^*$. If every $Q-\beta P$ were real-rooted,
then so would be $P$ by passage to the limit.
By Lemma~\ref{lem:proper-position}, after cancelling common factors
$Q/P$ has simple poles with negative residues. Its linear coefficient
at infinity is $(\lambda_{m+1}-\eta)/(\lambda_m-\eta)>1$, so its
derivative is at least this coefficient wherever defined. But at
$\xi=(2k+a)/(2m+s)$ we have $C_g(\xi)=0$,
$C_g'(\xi)=(2m+s)g(\xi)$ and $P(\xi)=(\tau_m^*-\eta)g(\xi)$, giving
\[
 (Q/P)'(\xi)=1+\frac{2m+s}{\tau_m^*-\eta}<1.
\]
This proves the asserted failure for some degree-$(m+1)$ input.
Finally, if $R\le\tau_m^*$, compose the real linear factors of $p$.
If $R>\tau_m^*$, choose $p(\lambda)=\lambda-\eta$ with
$\tau_m^*<\eta\le R$.
\end{proof}

We next prepare the continuation argument for quadratic factors of $p$ by
considering
\begin{equation}\label{eq:block}
 T=(J-\eta\Id)^2+\chi\Id,\qquad \eta\in\R,\quad\chi\ge0.
\end{equation}
All parameters in intermediate uniform assertions range over compact sets, with $a,b$ bounded away from zero.

\begin{lemma}[Multiplicity transfer to quadratic factors]\label{lem:transfer}
Fix an integer $m\ge1$, assume $\eta<\tau_m^*$, and put $L=J-\eta\Id$.
If $Lf$, with $f\in E_{m+1}$, has a multiple zero $\xi\in(0,1)$, then
$f$ has a zero at $\xi$ of multiplicity $e\ge4$, and
$\ord_\xi(Lf)=e-2$.  If $L^2f$ has a multiple zero $\xi\in(0,1)$,
then $f$ has a zero there of multiplicity $e\ge6$, and
$\ord_\xi(L^2f)=e-4$. For $T$ in \eqref{eq:block}, if $g\in R_m$ and
$1\le\ord_\xi g\le4$ at $\xi\in(0,1)$, then
$Tg(\xi)$ and $T(xg)(\xi)$ cannot both vanish. Moreover, if $g\in R_m$, $\xi\in(0,1)$, $g(\xi)\ne0$ and $Tg(\xi)=T(xg)(\xi)=0$, then
\begin{equation}\label{eq:deletion}
 T\bigl(g/(x-r)\bigr)(\xi)\ne0
\end{equation}
for each labelled root $r$ of $g$.
\end{lemma}
\begin{proof}
By Theorem~\ref{lem:scalar}, $J-\theta\Id$ preserves $E_{m+1}$ for
all $\theta$ in a neighborhood of $\eta$. Varying $\theta$ on both
sides of $\eta$ in Lemma~\ref{lem:tangent} gives $f(\xi)=0$ at a
multiple interior zero of $Lf$. If $f$ has a simple zero at $\xi$,
choose $f=(cx+d)g$ with $c\xi+d\ne0$. The affine-factor variations
give $Lg(\xi)=L(xg)(\xi)=0$, whereas
$[L,x]g(\xi)=2A(\xi)g'(\xi)\ne0$.
For $e\ge2$ the output order is $e-2$. Apply this twice, since
$Lf\in E_{m+1}$, to obtain the assertion for $L^2$.

If $L^2g$ and $L^2(xg)$ have a common interior zero $\xi$,
choose a nonzero real pair $(c,d)$ for which $L^2((cx+d)g)$
also has derivative zero at $\xi$, as in Theorem~\ref{lem:scalar}.
If $\ord_\xi g\le4$, the input has order at most five,
a contradiction. At a root of $g$ the term $\chi\Id$
does not change either value.

Finally, if $h=g/(x-r)$ also satisfied $Th(\xi)=0$, the two common-zero
equations would give $T(xh)(\xi)=T(x^2h)(\xi)=0$.  Then
$\widetilde g=(x-\xi)h\in R_m$ would have a simple zero at $\xi$ and satisfy
$T\widetilde g(\xi)=T(x\widetilde g)(\xi)=0$, contradicting the common-zero
exclusion just proved.
\end{proof}

\subsection{\texorpdfstring{Common zeros for inputs $x^k(1-x)^\ell$}{Common zeros for inputs x\string^k(1-x)\string^l}}\label{sec:gap}
The affine-factor variation in Section~\ref{sec:pencils} gives the common-zero equations
$Tg(\xi)=T(xg)(\xi)=0$. We now exclude such common zeros in $(0,1)$ for
$g=x^k(1-x)^\ell$ when $k+\ell$ is sufficiently large.
\begin{lemma}[Exclusion of common zeros for inputs $x^k(1-x)^\ell$]\label{lem:gap}
When the Jacobi parameters range over a compact subset of the positive
quadrant and $\eta,\chi$ remain bounded, the two functions $Tg$ and $T(xg)$
have no common zero in $(0,1)$ once $m$ is sufficiently large, uniformly for
\[
 g=x^k(1-x)^\ell,\qquad k,\ell\in\mathbb Z_{\ge0},\qquad k+\ell=m.
\]
\end{lemma}
\begin{proof}
Write $\Delta=-A=x(1-x)$ and
\begin{align}
 V&=m(m+s-1)-\eta-\frac{k(k+a-1)}x-\frac{\ell(\ell+b-1)}{1-x},\label{eq:V}\\
 d&=(2m+s)x-2k-a.
\end{align}
For any smooth function $F$,
\[
 \frac{(J-\eta\Id)(gF)}{g}
 =-\Delta F''+dF'+VF.
\]
Apply the conjugated operator twice to $1$ and to $x$. In the commutator the terms
containing $x$ cancel, leaving $-2\Delta V'+2dV+dd'$ since $d''=0$. Using $d'=2m+s$ gives
\begin{equation}\label{eq:gauge}
 u:=Tg/g=V^2-\Delta V''+dV'+\chi,
 \qquad w:=[T,x]g/(2g)=(V+m+s/2)d-\Delta V'.
\end{equation}
Since $T(xg)/g=xu+2w$, the common zeros of $Tg$ and $T(xg)$ in $(0,1)$ are precisely the solutions of $u=w=0$ there.  Since $\Delta V$ and $\Delta^2V'$ are polynomials of degree at most two, $G=\Delta w=(\Delta
V+(m+s/2)\Delta)d-\Delta^2V'$ has degree at most three. Its coefficient of $x^3$ is
$-(m(m+s)-\eta+s/2)(2m+s)$, which is nonzero for all sufficiently large $m$.

Suppose that $Tg$ and $T(xg)$ have a common zero in $(0,1)$ along a
sequence with $m\to\infty$.  Pass to a subsequence on which the Jacobi
parameters converge in the positive quadrant.

\paragraph{Both endpoint multiplicities tend to infinity.}
Set
\[
 x_0=k/m,\qquad \Delta_0=x_0(1-x_0),\qquad
 \sigma_m=\sqrt{\Delta_0/m},\qquad x=x_0+\sigma_mt.
\]
The exact identity
\[
 V=m-\eta-\frac{(mx-k)^2}{\Delta}
 +(mx-k)\left\{\frac{a-1}{x}-\frac{b-1}{1-x}\right\}
\]
gives the following limits locally uniformly for bounded $t$, together
with the first two derivatives with respect to $t$:
\[
 \frac Vm\to1-t^2,\qquad
 \frac d{2\sqrt{m\Delta_0}}\to t,\qquad
 \frac\Delta{\Delta_0}\to1.
\]
Indeed, $\sigma_m/x_0\le k^{-1/2}$ and
$\sigma_m/(1-x_0)\le\ell^{-1/2}$.
Thus $\Delta_0/\Delta\to1$ in $C^2$ on bounded
$t$-intervals, and the last term of $V/m$ is
$O(k^{-1/2}+\ell^{-1/2})$ there in $C^2$.
Since $m\Delta_0\to\infty$, substituting
$D_x=\sigma_m^{-1}d/dt$ in \eqref{eq:gauge} gives
\begin{equation}\label{eq:bulk}
 \frac{w}{2m\sqrt{m\Delta_0}}\to3t-t^3,
 \qquad \frac{u}{m^2}\to t^4-6t^2+3.
\end{equation}
The cubic polynomial
\[
 \frac{G(x_0+\sigma_m t)}{2m\Delta_0\sqrt{m\Delta_0}}
\]
converges coefficientwise to $3t-t^3$.  Indeed, the preceding limits give
convergence at four fixed values of $t$, which determines the four
coefficients.  Since the leading coefficient tends to $-1$, the zeros
remain bounded in the $t$-coordinate.  The possible limits of a common zero of $u$ and $w$ are
$t=0,\pm\sqrt3$, where the second limit in \eqref{eq:bulk} equals $3,-6,-6$.

\paragraph{One endpoint multiplicity remains bounded.}
Reflection interchanges $a$ with $b$ and $k$ with $\ell$. It takes $xg$ to $g(1-x)-xg(1-x)$, so by linearity the two reflected images still have a common zero. We may therefore suppose that $k$ is bounded. After passing to a subsequence, the
integer $k$ is fixed. Write $a$ for the limit of the left Jacobi parameters and put
$x=y/m$.  On compact sets away from
$y=0$,
\[
 V/m\to v=a+2k-y-\frac{k(k+a-1)}y,
 \qquad d\to2y-2k-a.
\]
The first convergence also holds after differentiating with respect to $y$
once or twice, by the rational expression for $V(y/m)/m$ in \eqref{eq:V}.
The expressions $G(y/m)$ and $y^2u(y/m)/m^2$ converge locally
uniformly away from $y=0$ to $G_{a,k}(y)$ and $U_{a,k}(y)$,
respectively, where
\begin{align}
 G_{a,k}(y)&=y\{(v+1)(2y-2k-a)-yv'\},\label{eq:edgeW}\\
 U_{a,k}(y)&=y^2\{v^2-yv''+(2y-2k-a)v'\}.\label{eq:edgeU}
\end{align}
The same interpolation argument gives coefficientwise
convergence of the cubic $G(y/m)$ to $G_{a,k}$.
Its leading coefficient tends to $-2$, so its zeros
remain bounded in the $y$-coordinate. If $k\ge1$, then
\[
 G_{a,k}(0)=k(k+a-1)(2k+a-1)>0.
\]
For $k=0$, the polynomial $G(x)$ has an exact factor $x$, so candidate
common zeros with $y>0$ are zeros of $G(y/m)/y$.  This quotient converges
to $G_{a,0}(y)/y$, whose constant term is $-a(a+1)\ne0$.  In both cases,
the relevant zeros remain bounded and bounded away from zero.

It remains to exclude a finite positive common zero for integer $k$.  Put
$D_y=\dd/\dd y$ and
\[
 P_a^{(2)}=-yD_y^2-aD_y,\qquad
 P_a^{(4)}=(P_a^{(2)})^2=(yD_y+a)(yD_y+a+1)D_y^2.
\]
For $y>0$, conjugating $P_a^{(2)}$ by $y^ke^{-y}$ gives $-yD_y^2+(2y-2k-a)D_y+v$. Applying its
square to $1$ and $y$ and using \eqref{eq:edgeW} and \eqref{eq:edgeU} gives
\[
 P_a^{(4)}(y^ke^{-y})=e^{-y}y^{k-2}U_{a,k}(y),
\]
\[
 P_a^{(4)}(y^{k+1}e^{-y})-yP_a^{(4)}(y^ke^{-y})
 =2e^{-y}y^{k-1}G_{a,k}(y).
\]
It suffices to exclude a common positive zero of the two images. For a
real-rooted polynomial $P\ne0$ and $\lambda=0,1$, the new zeros obtained
by applying $D_y$ or $yD_y+c$ ($c>0$) to $e^{-\lambda y}P$ satisfy, respectively,
\[
 -\lambda+P'/P=0,\qquad -\lambda+c/y+P'/P=0.
\]
All residues are positive. Each function with poles decreases strictly
between them, with one simple zero in each bounded gap and one further
zero to the right precisely when $\lambda=1$. At an input zero of multiplicity $e$, either operation reduces the
multiplicity to $e-1$, except that $yD_y+c$ preserves the multiplicity at zero. These zeros account for the degree of the polynomial
factor. For constant $P$ the derivative is $-\lambda e^{-\lambda y}P$.

Consequently a multiple zero away from zero after the four operations
requires an input zero of multiplicity at least six. Put
\[
 F_0=P_a^{(4)}(y^ke^{-y}),\qquad F_1=P_a^{(4)}(y^{k+1}e^{-y}).
\]
If $F_0$ and $F_1$ vanish at $\zeta>0$, then $F_0'(\zeta)\ne0$ and
$F_1-(F_1'(\zeta)/F_0'(\zeta))F_0$ has a multiple zero there. Its input
has at most a simple zero at $\zeta$, a contradiction.
\end{proof}

Lemma~\ref{lem:gap-real} extends the conclusion about $G_{a,k}$ and $U_{a,k}$ to $k\in\{0\}\cup[1,\infty)$. We use this extension in Lemma~\ref{lem:certificate} to obtain a cutoff criterion in real variables.

\subsection{Pure powers}\label{sec:local}
Composition gives $T=\sum_{j=0}^4c_jD_x^j$, where
\begin{align}
 c_4&=A^2,&c_3&=2A(A'+B),\notag\\
 c_2&=A(2+2s-2\eta)+B(A'+B),&c_1&=(s-2\eta)B,
 &c_0&=\eta^2+\chi.\label{eq:coeffs}
\end{align}

\begin{lemma}[Simplicity of the zeros of {$T[(x-r)^N]$} in $(0,1)\setminus\{r\}$]\label{lem:pure}
Uniformly on compact parameter sets with $a,b>0$, for all sufficiently large integers $N$, the polynomial $T[(x-r)^N]$ has no multiple zero in $(0,1)\setminus\{r\}$, for any $r\in[0,1]$.
\end{lemma}
\begin{proof}
For $N\ge4$ put $z=x-r$ and
\[
 F_{N,4}(x,r;\eta,\chi)=\sum_{j=0}^4 c_j(N)_jz^{4-j}.
\]
Then $T[(x-r)^N]=z^{N-4}F_{N,4}(x,r;\eta,\chi)$.
We give the calculation for a compact family of coefficients of
bounded degrees with $c_4=A^2$ and, at zero,
$c_3=\gamma x+O(x^2)$, $c_2=\delta+O(x)$, where
$\gamma,\delta>0$ and $\gamma^2>4\delta$. Assume the same conditions
after reflection at one. In \eqref{eq:coeffs} the data are
$2(a+1),a(a+1)$ at zero and the corresponding values with $b$ at one.

Suppose $F_{N,4}=\partial_x F_{N,4}=0$ off $r$ along a sequence
with $N\to\infty$. Pass to convergent coefficients and $x$, using
$\gamma,\delta$ for the limiting data. Since $F_{N,4}/N^4\to A^2$,
we may assume $x\to0$ by reflection. Set $t=Nx/z$. Then
\[
 0=\frac{F_{N,4}}{N^2z^2}
 =(1+o(1))t^2+(\gamma+o(1))t+\delta+o(1),
\]
since $|z|\le1$. Thus $t$ is bounded. Differentiating with $r$ fixed gives
\[
 0=\frac{\partial_xF_{N,4}}{N^3z}
 =\frac{(N)_4}{N^4}\frac{Nc_4'}z+
 \frac{(N)_3}{N^3}\left(c_3'+\frac{c_3}z\right)+O(N^{-1})
 =2t+\gamma+o(1).
\]
Here $c_4'=2x+O(x^2)$ and $x/z=t/N$. Any limit of $t$ would be a
double root of $t^2+\gamma t+\delta$, a contradiction.
\end{proof}

\subsection{Rescaling near an endpoint and counting real zeros}
At the left endpoint, the coefficients in \eqref{eq:coeffs} satisfy
\begin{equation}\label{eq:jet}
 c_4=x^2+O(x^3),\quad c_3=2(a+1)x+O(x^2),\quad
 c_2=a(a+1)+O(x),\quad c_1,c_0=O(1).
\end{equation}
Under $x=\varepsilon y$, multiplication of the operator by $\varepsilon^2$ gives the limiting operator
\begin{equation}\label{eq:Bessel}
 P_a^{(4)}=y^2D_y^4+2(a+1)yD_y^3+a(a+1)D_y^2.
\end{equation}
For real-rootedness under $yD_y+c$, $c>0$, see also \cite[Theorem~2]{Bunton}.
\begin{lemma}[Zero multiplicities under $yD_y+c$ and differentiation]\label{lem:euler-multiplicity}
Let $F\ne0$ be a real-rooted polynomial and let $a,c>0$. Then
$(yD_y+c)F$ is real-rooted, and the following multiplicity statements hold.
\begin{enumerate}
\item At a nonzero input root of multiplicity $v$, the output $(yD_y+c)F$ has multiplicity $v-1$. Every zero of $(yD_y+c)F$ away from the zero set of the input is simple.
\item At zero, $(yD_y+c)$ preserves the input multiplicity.
\end{enumerate}
Consequently, if $\deg F\ge2$, then $P_a^{(4)}F$ is real-rooted,
and any multiple root away from zero is inherited from an input zero of multiplicity
$v\ge6$ and has multiplicity $v-4$.  At the origin the exact identity is
\begin{equation}\label{eq:origin-multiplicity}
 \ord_0(P_a^{(4)}F)=\ord_0(F'').
\end{equation}
Thus an input multiplicity $v\ge2$ gives output multiplicity $v-2$; no such
subtraction rule is asserted for $v=0,1$.  In particular,
\begin{equation}\label{eq:origin-inheritance}
 \ord_0(P_a^{(4)}F)=\mu\ge2
 \quad\Longrightarrow\quad \ord_0 F=\mu+2\ge4.
\end{equation}
\end{lemma}
\begin{proof}
The logarithmic derivative argument in the proof of
Lemma~\ref{lem:gap} with $\lambda=0$ gives (1), (2),
and the analogous multiplicity rule for differentiation.
The factorization
$P_a^{(4)}=(yD_y+a)(yD_y+a+1)D_y^2$
then gives the assertions away from zero and
\eqref{eq:origin-multiplicity}.
A multiple zero of $F''$ is inherited through both
differentiations by Rolle's theorem, giving
\eqref{eq:origin-inheritance}.
\end{proof}

\begin{lemma}[Uniform local P\'olya factorization]\label{lem:local-polya}
Let $V_0$ be an open interval containing a real point $y_0$, let
$r\in\{2,4\}$, and let
\[
 L_j=\sum_{\nu=0}^r q_{\nu,j}(y)D_y^\nu
\]
have real smooth coefficients on $V_0$.  Assume that
$q_{\nu,j}\to q_{\nu,\infty}$ in $C^r_{\mathrm{loc}}(V_0)$ for every
$\nu$, and that the leading coefficients $q_{r,j}$ and $q_{r,\infty}$ are
nowhere zero and have one fixed sign on $V_0$. After multiplying all $L_j$
by $-1$ if this sign is negative, there are an interval $V\Subset V_0$
about $y_0$ and an index $j_0$ such that every $L_j$, $j\ge j_0$,
admits on $V$ a factorization
\begin{equation}\label{eq:polya-factorization}
 L_j u=\rho_{r,j}D_y\rho_{r-1,j}D_y\cdots D_y\rho_{1,j}D_y(\rho_{0,j}u),
\end{equation}
where all $\rho_{\nu,j}$ are positive and smooth.  Choose $v\ge r$ real zeros of a smooth real function $u$ in $V$, counted with multiplicity. Then $L_ju$ has at least $v-r$ zeros in their convex hull, with the zero function allowed as output. For any positive integer $k$, a point counts at least $k$ times if all derivatives of orders $0,\ldots,k-1$ vanish there.
\end{lemma}
The proof is given in Appendix~\ref{app:local-polya-proof}.

\begin{lemma}[Endpoint rescaling and root counts]\label{lem:rescaling}
Let
\[
 T_j=\sum_{\nu=0}^4 c_{\nu,j}(x)D_x^\nu
\]
be a family of real polynomial-coefficient operators that converge
coefficientwise in a fixed finite-dimensional space of polynomial coefficients,
with left-endpoint coefficients satisfying, uniformly near zero,
\[
 c_{4,j}=x^2+O(x^3),\quad c_{3,j}=2(a_j+1)x+O(x^2),\quad
 c_{2,j}=a_j(a_j+1)+O(x),\quad c_{1,j},c_{0,j}=O(1),
\]
where $a_j\to a>0$. Assume $e\ge2$ and suppose
\[
 f_j(x)=h_j(x)\prod_{i=1}^e(x-r_{i,j}),\qquad
 r_{i,j}=\varepsilon_j\rho_{i,j},\qquad \varepsilon_j\downarrow0,
\]
where $f_j$ and $h_j$ have real coefficients, $h_j(0)\ne0$, the
$\rho_{i,j}$ remain bounded, and the monic polynomials
$F_j(y)=\prod_i(y-\rho_{i,j})$ converge coefficientwise to a real-rooted
degree-$e$ polynomial $F$. Assume also that
\begin{equation}\label{eq:slow-factor}
 \frac{h_j(\varepsilon_j y)}{h_j(0)}\longrightarrow1
\end{equation}
uniformly on every fixed complex disk. Then
\begin{equation}\label{eq:rescaled-convergence}
 G_j(y):=\frac{\varepsilon_j^{2-e}}{h_j(0)}(T_jf_j)(\varepsilon_j y)
 \longrightarrow P_a^{(4)}F(y)
\end{equation}
locally uniformly. If $\zeta$ is a zero of $P_a^{(4)}F$ of multiplicity $\mu$, each sufficiently small disk
centered at $\zeta$ contains exactly $\mu$ zeros of $G_j$ for all sufficiently large $j$. A
sufficiently large fixed disk centered at zero contains exactly $e-2$ zeros of $G_j$ for
all sufficiently large $j$.

\end{lemma}
\begin{proof}
Put $H_j(y)=h_j(\varepsilon_jy)/h_j(0)$. Then
\[
 f_j(\varepsilon_jy)
 =h_j(0)\varepsilon_j^eH_j(y)F_j(y).
\]
By \eqref{eq:slow-factor} and Cauchy's estimates,
$H_jF_j\to F$ locally uniformly together with
the first four derivatives.

Under $x=\varepsilon_j y$, the coefficient of
$D_y^\nu$ in the rescaled operator is
$\varepsilon_j^{2-\nu}c_{\nu,j}(\varepsilon_j y)$.
The stated endpoint expansions give convergence to
$P_a^{(4)}$.
Applying the rescaled operators to $H_jF_j$
gives \eqref{eq:rescaled-convergence}.

The leading coefficient of $P_a^{(4)}F$ is
$e(e-1)(e+a-2)(e+a-1)>0$, so its degree is $e-2$.
Rouch\'e's theorem gives the stated local counts
and the total count $e-2$ inside a sufficiently
large circle.
\end{proof}

\begin{lemma}[Reality of endpoint root clusters]\label{lem:cluster}
Let $T_j$ be a sequence of real polynomial-coefficient fourth-order operators
satisfying the coefficient expansions \eqref{eq:jet}, with $a$ replaced by $a_j$, uniformly near zero.
The degrees of the coefficient polynomials are bounded independently of $j$,
their coefficient vectors range over a compact set, and $a_j\to a>0$.
Let $f_j$ be
real-rooted polynomials of one fixed degree, converging projectively to a
real-rooted polynomial $f_*$ having a zero of multiplicity $e\ge4$ at zero
and no other zero in a fixed neighborhood of zero.  Then the $e-2$ zeros of
$T_jf_j$ that converge to zero are all real for all sufficiently large $j$.
The same conclusion holds at $1$ provided the reflected operators
$ST_jS$, where $(Sf)(x)=f(1-x)$, satisfy the hypotheses at $0$ and
the limiting input has multiplicity $e\ge4$ at $1$.
\end{lemma}
\begin{proof}
Write $B=P_a^{(4)}$. From any
subsequence we may extract one on which the operator coefficients
converge. It suffices to prove the assertion on such a subsequence. We use only that the
$e$ roots tending to zero are real and the others stay away from zero.
Up to a scalar, write
\[
 f_j=h_j\prod_{i=1}^e(x-r_{i,j}),\qquad h_j(0)=1,\qquad
 |r_{1,j}|\le\cdots\le |r_{e,j}|.
\]
The coefficients of $h_j$ are bounded, since each remaining root $b_j$
stays away from zero and contributes a factor $1-x/b_j$. Passing to a further subsequence gives
$f_j\to x^eh$ with $h(0)=1$. By the endpoint expansions, the limiting output has a nonzero lowest-degree
term of degree $e-2$, with coefficient equal to that of $y^{e-2}$ in $By^e$.
Rouch\'e's theorem thus counts exactly $e-2$ output zeros near zero.

Suppose that nonreal output zeros $z_j$ tend to zero. Set
\[
 \varepsilon_j=\max\{|z_j|,|r_{4,j}|\}.
\]
Pass to a subsequence on which $\varepsilon_j\downarrow0$,
$z_j/\varepsilon_j\to\zeta$ and all
$r_{i,j}/\varepsilon_j$ converge in the extended real line.
Let $F$ be monic with the finite limits as roots, counted
with multiplicity. Then $\deg F\ge4$.

Put $e'=\deg F$ and write
\[
 f_j=\widehat h_j\prod_{i=1}^{e'}(x-r_{i,j}).
\]
Each remaining root $b_j$ satisfies
$|b_j|/\varepsilon_j\to\infty$, so
$\widehat h_j(\varepsilon_j y)/\widehat h_j(0)\to1$
locally uniformly.

With $d_j=\varepsilon_j^{e'}\widehat h_j(0)$,
Lemma~\ref{lem:rescaling} gives
\[
 \frac{f_j(\varepsilon_j y)}{d_j}\to F(y),
 \qquad
 \frac{\varepsilon_j^2}{d_j}
 (T_jf_j)(\varepsilon_j y)\to BF(y).
\]
The limit $BF$ is nonzero
and real-rooted. Hence $\zeta$ is real, and conjugacy gives it
multiplicity $\mu\ge2$ in $BF$.

If $\zeta=0$, then $\varepsilon_j=|r_{4,j}|$ eventually, so at most
$3$ roots of $F$ are zero. Lemma~\ref{lem:euler-multiplicity} requires
$\mu+2$ such roots. Thus $\zeta\ne0$ and the same lemma gives $\mu+4$
roots of $F$ at $\zeta$. Near $\zeta$ the rescaled coefficients converge
in $C^4$ and the limiting leading coefficient never vanishes. Choose a
small closed disk about $\zeta$ avoiding zero and all other zeros of $BF$,
with its real diameter contained in the common interval supplied by
Lemma~\ref{lem:local-polya}. For large $j$ this diameter contains the
$\mu+4$ nearby real input zeros, giving at least $\mu$ real output zeros
in the disk. Rouch\'e's theorem counts
exactly $\mu$ zeros there, contradicting the nonreal pair. Reflection
gives the assertion at one.
\end{proof}

\subsection{Endpoint multiplicities requiring a local argument}
For an integer $m\ge1$ and $\eta<\tau_m^*$, let $h\in R_d$, where
$d=m-1$ or $m$, and suppose $h(0)\ne0$. By \eqref{eq:coeffs},
\begin{equation}\label{eq:end1}
 \frac{T(xh)(0)}{h(0)}
 =-a\left\{s-2\eta+2(a+1)\sum_{r\in Z(h)}r^{-1}\right\}<0.
\end{equation}
Indeed, putting $c=\min\{a,b\}$, \eqref{eq:scalar-bound} gives
$\eta<mc$, while the sum over the roots, counted with multiplicity,
is at least $m-1$. Thus the expression in braces exceeds
$s-2c+2(m-1)(a+1-c)\ge0$.

\begin{lemma}[Low endpoint multiplicities]\label{lem:low-endpoint}
Fix an integer $m\ge1$ and let $T$ be as in \eqref{eq:block},
with $\eta<\tau_m^*$. If $T$ preserves $E_{m+1}$ and $Tf$, with
$f\in E_{m+1}$, has a multiple zero at an endpoint, then the
input multiplicity there is at least four.
\end{lemma}
\begin{proof}
By reflection it suffices to consider zero. If the input multiplicity
is $e\le1$, choose the affine factor nonzero at zero and write
$g=x^eh$, where $h\in R_{m-e}$ and $h(0)\ne0$.
The common-zero equations $Tg(0)=T(xg)(0)=0$ imply $T(xh)(0)=0$,
contrary to \eqref{eq:end1}.
For $e\ge2$ write the full input as $x^e h$ with
$h(0)\ne0$. Then
\begin{equation}\label{eq:indicial}
 T(x^e h)=e(e-1)(e-1+a)(e-2+a)h(0)x^{e-2}+O(x^{e-1}).
\end{equation}
Thus $e=2,3$ give orders zero and one, respectively.
\end{proof}

\subsection{Quadratic factors and the main theorems}\label{sec:blocks}
\begin{lemma}[At most one zero outside the interval]\label{lem:budget}
Fix an integer $m\ge1$ and let $T$ be as in \eqref{eq:block},
with $\eta<\tau_m^*$. If $T$ maps every degree-$(m+1)$ input
in $E_{m+1}$ to a real-rooted polynomial, then it preserves $E_{m+1}$.
\end{lemma}
\begin{proof}
Put $L=J-\eta\Id$ and let $g\in R_m$ have simple interior roots.
By Theorem~\ref{lem:scalar}, both $Lg$ and $L^2g$ belong to $R_m$
with all roots interior and leading coefficients of the same sign as
that of $g$. Thus $Tg/g=L^2g/g+\chi>0$ for $x\notin(0,1)$.
Equation~\eqref{eq:end1} and its reflection give
\[
 \frac{T(xg)(0)}{Tg(0)}<0,\qquad
 \frac{T(xg)(1)}{Tg(1)}=1-\frac{T((1-x)g)(1)}{Tg(1)}>1.
\]
The diagonal entries $(\lambda_j-\eta)^2+\chi$ for $j=m,m+1$
are positive, so the exterior argument after Lemma~\ref{lem:tangent}
applies.
\end{proof}

\begin{theorem}[Preservation for quadratic factors]\label{thm:blocks}
Fix $a,b>0$, an integer $m\ge1$, $\eta<\tau_m^*$ and $\chi\ge0$.
Put $T_t=(J-\eta\Id)^2+t\chi\Id$ for $0\le t\le1$.
Suppose that for every $t\in[0,1]$ the following hold.
\begin{enumerate}
\item For every $r\in I$, $T_t[(x-r)^{m+1}]$ has no multiple zero
in $(0,1)\setminus\{r\}$.
\item For $g=x^k(1-x)^{m-k}$, $k=0,\ldots,m$, the polynomials
$T_tg$ and $T_t(xg)$ have no common zero in $(0,1)$.
\end{enumerate}
Then $T_1$ preserves $E_{m+1}$. In particular, the operators
$(J_{a,b}-\eta\Id)^2+\chi\Id$ preserve $E_{m+1}$ for all sufficiently large
integers $m$, uniformly when $(a,b)$ and $(\eta,\chi)$ range over compact
subsets of $(0,\infty)^2$ and $\R\times[0,\infty)$, respectively.
\end{theorem}
\begin{proof}
Theorem~\ref{lem:scalar} gives preservation by $T_0$. The diagonal
entries in degrees $m,m+1$ are positive along the path.
If preservation fails, Lemmas~\ref{lem:budget} and
\ref{lem:projective-boundary} give a nonreal pair tending to a multiple
zero $\xi\in I$ of $T_{t_*}f_*$.

At an endpoint Lemmas~\ref{lem:low-endpoint} and \ref{lem:cluster}
exclude this pair. At an interior input zero of order $e\ge4$,
the output order is $e-4$ since $A(\xi)^2\ne0$.
The output zero is multiple, so $e\ge6$.
Lemma~\ref{lem:local-polya} gives at least $e-4$
real output zeros near $\xi$ from the $e$ nearby
real input zeros, and Rouch\'e's theorem gives exactly
$e-4$ output zeros there.
This excludes the nonreal pair.
For $1\le e\le3$, choose the affine decomposition so that $g$ retains
a zero at $\xi$ (if $e=1$, remove a different root or choose the
constant factor at infinity). Then $1\le\ord_\xi g\le3$ and the
affine-factor variations contradict Lemma~\ref{lem:transfer}.

If $f_*(\xi)\ne0$, \eqref{eq:deletion} gives the nonvanishing required
for the root variation after Lemma~\ref{lem:tangent}.
The input is proportional to $(x-r)^{m+1}$ or $g$ is proportional to
$x^k(1-x)^{m-k}$. Conditions (1) and (2) exclude these cases.
The uniform assertion follows from Lemmas~\ref{lem:margin},
\ref{lem:pure} and \ref{lem:gap}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Factor $p$ over $\R$. Each real shift lies in $[-R,R]$ and each
conjugate pair gives $(\eta,\chi)\in[-R,R]\times[0,R^2]$. By
Lemma~\ref{lem:margin} and Theorems~\ref{lem:scalar} and \ref{thm:blocks},
all factors preserve
$E_{m+1}$ and both affine degrees above a common cutoff. So does any
finite composition, up to a nonzero scalar.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:iff}]
Sufficiency is Theorem~\ref{thm:main}. If $a\le0$, take $p(\lambda)=\lambda-1$ and $f_n=(x-1)^n$. Direct calculation gives
\begin{equation}\label{eq:necessary}
 (J-\Id)f_n=(x-1)^{n-1}\{(\lambda_n-1)x+1-na\}.
\end{equation}
For every sufficiently large $n$ the extra zero $(na-1)/(\lambda_n-1)$ is negative. Thus eventual interval preservation fails when $a\le0$.  The case
$b\le0$ follows after the change of variable $x\mapsto1-x$, which
interchanges the Jacobi parameters $a$ and $b$. For positive $a$, the same formula gives a negative zero whenever
$na<1$ and $\lambda_n>1$.  Thus no cutoff can be uniform as $a$ tends
to zero through positive values, even with $b>0$ fixed.
\end{proof}

\section{Consequences and quantitative cutoffs}\label{sec:consequences}
\subsection{Finite stabilization and the Jacobi commutant}
We use $M_{\ge n}^T$ as in Section~1.2, not the minimal
invariant set in one fixed degree.

\begin{corollary}[Finite stabilization of the minimal invariant set]\label{cor:minimal}
Let $a,b>0$ and let $p\in\R[\lambda]$ be nonconstant. With the cutoff in Theorem~\ref{thm:main},
\[
 M_{\ge n}^{p(J_{a,b})}=[0,1]\qquad(n\ge N).
\]
\end{corollary}
\begin{proof}
Theorem~\ref{thm:main} gives invariance since a polynomial with zeros
in $[0,1]$ is real up to a scalar. For $r=\deg p$, the coefficient of $D_x^{2r}$ in $p(J_{a,b})$ is a
nonzero multiple of $[x(x-1)]^r$, of degree $2r$.
Thus the Fuchs index is zero and \cite[Theorem~2.2(3)]{ABS} forces
every invariant set to contain the convex hull $[0,1]$.
\end{proof}

\begin{proposition}[The Jacobi commutant]\label{prop:commutant}
For arbitrary real $a,b$, every finite-order differential operator with
real polynomial coefficients that commutes with $J_{a,b}$ is a polynomial
in $J_{a,b}$.
\end{proposition}
\begin{proof}
Suppose $T$ has order $q$ and leading coefficient $Q$. Since $[J,T]=0$, the coefficient
$2AQ'-qA'Q$ of $D_x^{q+1}$ vanishes. Hence on $\R\setminus\{0,1\}$ we have
\[
 \left(Q^2/A^q\right)'=0.
\]
On $x>1$, the quotient $Q^2/A^q$ is a positive constant, and the resulting polynomial identity holds on all of $\R$.  Since $A$ has simple zeros, the identity $Q^2=c^2A^q$ forces $q=2r$, and we can choose the
sign of $c$ so that $Q=cA^r$. Subtract $cJ^r$ and induct on the order.
For order zero the same equation gives $Q'=0$.
\end{proof}

\begin{corollary}[Uniform preservation for noncommuting products]\label{cor:noncommutative}
Fix a compact set of positive Jacobi parameters $K_0$ and a number $R$
that bounds the moduli of the zeros of each polynomial below.
With the cutoff from Theorem~\ref{thm:main}, every finite product
\[
 p_q(J_{a_q,b_q})\cdots p_1(J_{a_1,b_1}),
 \qquad p_j\in\R[\lambda]\setminus\{0\},\quad (a_j,b_j)\in K_0,\quad Z(p_j)\subseteq\{|\lambda|\le R\},
\]
preserves $E_{m+1}$ for every $m\ge N$.  The cutoff is independent of $q$, of the degrees of $p_1,\ldots,p_q$, and of their zero multiplicities.
\end{corollary}
\begin{proof}
Every factor preserves $E_{m+1}$ with the same cutoff and preserves
the affine degree of each input.  Apply the factors successively; no
commutation relation is needed.
\end{proof}

For fixed $a,b>0$, the example \eqref{eq:nonspectral-preserving} gives such a
product that does not belong to $\R[J_{a,b}]$.

\subsection{Low-degree failure and finite-degree decidability}\label{sec:distinctions}
\paragraph{No cutoff depending only on the order of the operator.}
Fix $a,b>0$, an integer $d\ge2$, and $\varepsilon>0$. Put
\[
 p_d(\lambda)=(\lambda-\lambda_d)^2+\varepsilon.
\]
All eigenvalues $p_d(\lambda_j)$ of $p_d(J)$ are positive. Use
$Jx^j=\lambda_jx^j-j(j+a-1)x^{j-1}$ twice, noting that $\lambda_d-\lambda_{d-1}=2d+s-2$.
This gives
\begin{equation}\label{eq:latefailure}
 p_d(J)x^d=x^{d-2}\{\varepsilon x^2+
 d(d+a-1)[(2d+s-2)x+(d-1)(d+a-2)]\}.
\end{equation}
All three coefficients are positive, so the two roots cannot both lie in $I$.

\paragraph{The leading coefficient does not determine eventual preservation.}
Keep $a,b>0$. For every real $\varepsilon\ne0$ the operator
\[
 J_{a,b}^2+\varepsilon D_x^3
\]
fails interval preservation in \emph{every} degree $n\ge3$. If $\varepsilon>0$, apply it to $x^n$. After division by $x^{n-3}$ the resulting cubic has positive leading coefficient $\lambda_n^2$ and positive constant term $\varepsilon(n)_3$, impossible for three roots in $[0,1]$. If $\varepsilon<0$, apply it to $(x-1)^n$ and use $y=x-1$: a cubic with all roots in $[-1,0]$ and positive leading coefficient must have nonnegative constant term, whereas the constant here is $\varepsilon(n)_3<0$.

The leading coefficient remains $[x(x-1)]^2$.

There are also arbitrarily small perturbations outside $\R[J_{a,b}]$ that preserve the
interval.  If $\delta\ne0$ and $a+\delta>0$, set
\begin{equation}\label{eq:nonspectral-preserving}
 S_\delta=J_{a+\delta,b}J_{a,b}
 =J_{a,b}^2+\delta(x-1)D_x J_{a,b}.
\end{equation}
Each Jacobi factor maps $R_n$ into $R_n$ for every $n\ge1$ by
Theorem~\ref{lem:scalar} with $\eta=0$; constants can be sent to zero.
Thus $S_\delta R_n\subseteq R_n$ for $n\ge1$.  Its highest derivative
coefficient is $[x(x-1)]^2$, and $S_\delta$ tends coefficientwise to $J_{a,b}^2$.  Nevertheless, with $s=a+b$,
\[
 [J_{a,b},S_\delta]x=sb\delta\ne0.
\]
Hence $S_\delta\notin\R[J_{a,b}]$.

\begin{remark}[Invariant unbounded sets]\label{rem:unbounded-interval}
Let $S$ be closed and unbounded. For the notion of invariance used in
Corollary~\ref{cor:minimal}, which allows zero outputs and a drop in degree, invariance in
all sufficiently high degrees implies invariance in every degree
\cite[Theorem~2.2(2)]{ABS}. Indeed, multiply the input by enough
factors $1-x/r$ to reach the required degree, with $r\in S$ tending
to infinity in modulus. Hurwitz's theorem on disks disjoint from $S$
gives the claim for a nonzero limiting image. For example,
\[
 \bigl(((-D_x^2+2xD_x)-4\Id)^2+\varepsilon\Id\bigr)x^2
   =\varepsilon x^2+8,
\]
\[
 \bigl(((-xD_x^2+(x-\alpha-1)D_x)-2\Id)^2+\varepsilon\Id\bigr)x^2
   =\varepsilon x^2+2(\alpha+2)x+2(\alpha+2)(\alpha+1).
\]
For $\varepsilon>0$, the first output has nonreal zeros and the second
has no zero in $[0,\infty)$ when $\alpha>-1$. Thus eventual invariance fails for
$\R$ in the Hermite case and for $[0,\infty)$ in the Laguerre case.
\end{remark}

\paragraph{Fixed-degree semialgebraic decidability.}
For fixed $n$, set $f=\prod_{i=1}^n(x-r_i)$ and quantify over all
$r_i\in I$. Require $p(J)f=0$ or, for some $d\in\{0,\ldots,n\}$,
\[
 p(J)f=c\prod_{j=1}^d(x-s_j),\qquad c\in\R\setminus\{0\},\quad s_j\in I.
\]
Comparing coefficients gives a first-order formula over the reals,
decidable by quantifier elimination for real algebraic data.
To require exact degree, retain only the nonzero case $d=n$.

\subsection{Linear and computable cutoffs}\label{sec:quantitative}
For a cutoff valid in every higher degree we replace the list of
input roots by conditions in a fixed number of real variables.
Theorems~\ref{lem:scalar} and \ref{thm:blocks} give the preservation
criteria, and Lemma~\ref{lem:certificate} gives the linear bound.

For a nonempty compact $K_0\subset (0,\infty)^2$, let
$N_{E}(K_0,R)$ be the least positive integer $N$ such that the conclusion
of Theorem~\ref{thm:main} on $E_{m+1}$ holds for every integer $m\ge N$.
For a singleton we write $N_{E}(a,b;R)$.  The index is $m$, not the
input degree $m+1$.  Define $N_{R}$ similarly using only $R_m$.

\begin{theorem}[Linear cutoff in the maximum root modulus]\label{thm:linear-cutoff}
For every nonempty compact $K_0\subset (0,\infty)^2$ there is a constant
$C_{K_0}$ such that
\begin{equation}\label{eq:linear-upper}
 N_{R}(K_0,R)\le N_{E}(K_0,R)
 \le \left\lceil C_{K_0}(1+R)\right\rceil\qquad(R\ge0).
\end{equation}
For each fixed $a,b>0$,
\begin{equation}\label{eq:linear-lower}
 \liminf_{R\to\infty}\frac{N_{E}(a,b;R)}{R}
 \ge \max\{1,2/a,2/b\},\qquad
 \liminf_{R\to\infty}\frac{N_{R}(a,b;R)}{R}
 \ge \max\{1,1/a,1/b\}.
\end{equation}
In particular both cutoff functions have linear growth in $R$ on every fixed
nonempty compact Jacobi-parameter set, as $R\to\infty$.  The two lower bounds concern
different input classes; no equality of their optimal constants is asserted.
For polynomials $p$ all of whose zeros lie in $[-R,R]$,
the least common cutoff for preservation of $E_{m+1}$,
divided by $R$, tends to $\max\{1,2/a,2/b\}$ as $R\to\infty$.
\end{theorem}

\paragraph{Uniform exclusion when the degree dominates the maximum root modulus.}
The polynomial preservation theorem uses integer endpoint multiplicities.
The effective criterion below also quantifies over real exponents, for which
we need the following separate endpoint calculation.

\begin{lemma}[Absence of common positive zeros in the endpoint limit]\label{lem:gap-real}
Let $a>0$ and let $k\in\{0\}\cup[1,\infty)$.  The two limiting polynomials
$G_{a,k}$ and $U_{a,k}$ in \eqref{eq:edgeW}--\eqref{eq:edgeU} have no common zero in $(0,\infty)$.  This extends the endpoint calculation in Lemma~\ref{lem:gap}
from integer multiplicities to the real exponents used in the effective
real-algebraic criterion below.
\end{lemma}
\begin{proof}
In \eqref{eq:edgeW}--\eqref{eq:edgeU} write $\kappa=k(k+a-1)$. Then $yv=(2k+a)y-y^2-\kappa$ and
\[
\begin{aligned}G_{a,k}&=((2k+a+1)y-y^2-\kappa)(2y-2k-a)+y^2-\kappa,\\U_{a,k}&=((2k+a)y-y^2-\kappa)^2+2\kappa+(2y-2k-a)(\kappa-y^2).\end{aligned}
\]
For $k=0$ divide these polynomials by $y$ and $y^2$, respectively. Compute the Sylvester
determinant in the order $G,U$, using degrees $2,2$ after this division and $3,4$ for
$k\ge1$.
For $k=0$, the resultant with respect to $y$ is
\begin{equation}\label{eq:res0}
 \Res_y\left(G_{a,0}/y,U_{a,0}/y^2\right)=-a(a+1)^2\ne0.
\end{equation}
For $k\ge1$, put $\alpha=2k+a-2$ and $\beta=a^2+4k-4$.
Both are positive, and the resultant is
\begin{equation}\label{eq:res}
\begin{aligned}
 \Res_y(G_{a,k},U_{a,k})=\kappa\big[&
 \beta^4+(2\alpha+9)\beta^3+9(\alpha+1)(\alpha+3)\beta^2\\
 &+(16\alpha^3+126\alpha^2+270\alpha+135)\beta\\
 &+\alpha(8\alpha^3+72\alpha^2+189\alpha+108)\big]>0.
\end{aligned}
\end{equation}
Thus neither resultant vanishes in its stated range. For the limiting argument below, $G_{a,0}/y$ has constant
term $-a(a+1)$, whereas $G_{a,k}(0)=k(k+a-1)(2k+a-1)>0$ for $k\ge1$. Both the reduced
quadratic and the unreduced cubic have leading coefficient $-2$.
\end{proof}
\paragraph{A finite algebraic criterion for a sufficient cutoff.}
In the following conditions we allow $m,k,\ell$ to be real.
For real $t$, use $\lambda_t=t(t+s-1)$ and the falling factorials
as in Section~\ref{sec:background}.
For $k+\ell=m$ put
\[
 \kappa=k(k+a-1),\quad \upsilon=\ell(\ell+b-1),\quad
 \Delta=x(1-x),
\]
\[
 d=(2m+s)x-2k-a,\qquad
 V_0=(\lambda_m-\eta)\Delta-\kappa(1-x)-\upsilon x,
 \qquad V_1=\kappa(1-x)^2-\upsilon x^2.
\]
Here $V_0=\Delta V$ and $V_1=\Delta^2V'$. In particular,
$-\,\Delta^3V''=2\kappa(1-x)^3+2\upsilon x^3$.
Since $\Delta>0$ on $(0,1)$, the equations $u=w=0$ there are equivalent to
$U=G=0$ for the following polynomials:
\begin{align}\label{eq:certificate-UW}
 G&=(V_0+(m+s/2)\Delta)d-V_1=\Delta w,\notag\\
 U&=V_0^2+2\kappa(1-x)^3+2\upsilon x^3+dV_1+\chi\Delta^2
   =\Delta^2u.
\end{align}
Use $F_{m+1,4}$ from the proof of Lemma~\ref{lem:pure}, evaluating
its coefficients at real $m+1$ and holding $r$ fixed when
differentiating in $x$.

For real $m\ge4$ and $\Lambda\ge1$, consider the following conditions.
\begin{enumerate}
\item[(C1)] $\tau_{m,k}>\Lambda$ for every real $0\le k\le m$.
\item[(C2)] For $|\eta|\le\Lambda$, $0\le\chi\le\Lambda^2$,
$r\in[0,1]$ and $x\in(0,1)\setminus\{r\}$, the values
$F_{m+1,4}$ and $\partial_x F_{m+1,4}$ do not vanish together.
\item[(C3)] For $|\eta|\le\Lambda$, $0\le\chi\le\Lambda^2$,
$k+\ell=m$, $k,\ell\in\{0\}\cup[1,\infty)$ and $0<x<1$,
the polynomials $U,G$ in \eqref{eq:certificate-UW} do not vanish together.
\end{enumerate}
In (C1), clearing the positive denominator
$(2k+a)(2(m-k)+b)$ gives a polynomial inequality without changing its sign.

\begin{lemma}[Sufficiency and uniform validity of the criterion]\label{lem:certificate}
If $m\ge4$ is an integer, $a,b>0$, and (C1)--(C3) hold, then $q(J)$
preserves $E_{m+1}$ whenever $q$ is a real linear polynomial or a
real quadratic polynomial with conjugate zeros, all of modulus at most
$\Lambda$.  For every compact subset $K_0$ of $(0,\infty)^2$ there is $C\ge4$ such that
\begin{equation}\label{eq:certificate-cone}
 (a,b)\in K_0,\quad \Lambda\ge1,\quad m\ge C\Lambda
 \quad\Longrightarrow\quad \text{(C1)--(C3) hold}
\end{equation}
for all real $m$ in the displayed range.
\end{lemma}
\begin{proof}
For integer $m\ge4$, (C1) gives $\tau_m^*>\Lambda$, so
Theorem~\ref{lem:scalar} applies to every linear factor.
After normalization, a quadratic factor has the form
$(\lambda-\eta)^2+\chi$ with $|\eta|\le\Lambda$ and
$0\le\chi\le\Lambda^2$. Since $\eta<\tau_m^*$, apply
Theorem~\ref{thm:blocks}. Along its path, for $x\ne r$,
\[
 T_t[(x-r)^{m+1}]=(x-r)^{m-3}F_{m+1,4}(x,r;\eta,t\chi).
\]
Thus (C2) excludes the multiple zeros in condition (1) of that
theorem, and (C3), by \eqref{eq:certificate-UW}, excludes the
common zeros in condition (2).

For uniform validity, suppose that one condition fails along a
sequence with convergent Jacobi parameters in $K_0$,
$\Lambda_j\ge1$ and real $m_j$ satisfying $m_j/\Lambda_j\to\infty$.
Write $m=m_j$ and $\Lambda=\Lambda_j$.
Lemma~\ref{lem:margin} gives (C1) for large $j$.

For (C2), put $n=m+1$, $z=x-r$, $F=F_{n,4}(x,r;\eta,\chi)$ and
$F^0=F_{n,4}(x,r;0,0)$. By \eqref{eq:coeffs},
\[
 F-F^0=-2\eta(n)_2Az^2-2\eta nBz^3+(\eta^2+\chi)z^4.
\]
Since $\eta=o(n)$ and $\chi=o(n^2)$, the difference divided by
$n^4$ tends to zero. As in Lemma~\ref{lem:pure}, a limiting common
zero of $F,\partial_xF$ must lie at an endpoint; reflect to take $x\to0$.
With $t=nx/z$ and $A=(x-1)tz/n$, the difference divided by $n^2z^2$
is $o(1)t+o(1)$, and its $x$-derivative divided by $n^3z$ is
$O(|\eta|/n+(\eta^2+\chi)/n^3)=o(1)$.
The first scaled equation in the proof of Lemma~\ref{lem:pure}
therefore gives bounded $t$, and the derivative equation gives the
same contradictory double root. The calculations apply to real $n$
since they use only the polynomial expressions in $n$.

For (C3), the limits in the proof of Lemma~\ref{lem:gap} are unchanged:
the shift in $V/m$ is $-\eta/m\to0$, its derivatives are unchanged,
and $\chi/m^2\to0$. If both exponents tend to infinity, the cubic
limit and \eqref{eq:bulk} exclude a common zero. Otherwise reflect
if necessary and pass to a subsequence with $k_j\to k$. If $k=0$,
then $k_j=0$ eventually and we divide $G(y/m)$ by $y$.
The coefficientwise limits and the nonzero constant terms and
leading coefficients in Lemma~\ref{lem:gap-real} keep the candidate
roots bounded and away from zero. The limits
\eqref{eq:edgeW}--\eqref{eq:edgeU} and Lemma~\ref{lem:gap-real}
exclude a positive common zero. This proves (C3) for large $j$
and completes the contradiction.
\end{proof}

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:linear-cutoff}]
Let $C$ be the constant for $K_0$ in Lemma~\ref{lem:certificate}. We take $C_{K_0}=C$ and set $\Lambda=1+R$.
For every integer $m\ge C\Lambda$,
Lemma~\ref{lem:certificate} ensures preservation
of $E_{m+1}$ by each linear or irreducible
quadratic factor of $p$ evaluated at $J$. Finite composition and multiplication by
a nonzero constant preserve the same class. Preservation of $E_{m+1}$ implies preservation
of $R_m$, which proves \eqref{eq:linear-upper}.
\end{proof}

\paragraph{Lower bounds for $E_{m+1}$ and $R_m$.}
\begin{proof}[Proof of the lower bounds in Theorem~\ref{thm:linear-cutoff}]
Put $d=\min\{1,a/2,b/2\}$. By Lemma~\ref{lem:margin},
$\tau_m^*/m\to d$. If $c>1/d$, then $\tau_m^*\ge R$ for every
integer $m\ge cR$ once $R$ is sufficiently large. If $0<c<1/d$,
then $\tau_{\lfloor cR\rfloor}^*<R$ for sufficiently large $R$.
Theorem~\ref{lem:scalar} therefore gives $1/d$ as the limiting cutoff
divided by $R$ when $p$ is restricted to real-rooted polynomials.
The unrestricted cutoff cannot be smaller.

For inputs in $R_n$, the identity
\begin{equation}\label{eq:interval-M-witness}
 (J-R\Id)(x-1)^n
 =(x-1)^{n-1}\{(\lambda_n-R)x+R-na\}
\end{equation}
shows that $(J-R\Id)(x-1)^n$ has an additional negative zero whenever
$\lambda_n>R$ and $na<R$.  Taking $n=\lfloor cR\rfloor$, $0<c<1/a$,
and then using reflection gives the terms $1/a$ and $1/b$ in the lower
bound for $N_R$.  To obtain the additional term $1$, take
$k=\lfloor n/2\rfloor$, $\ell=n-k$, and
$g=x^k(1-x)^\ell$.  Set
\[
 \kappa=k(k+a-1),\quad \upsilon=\ell(\ell+b-1),\quad
 \eta=\lambda_n-(\sqrt\kappa+\sqrt\upsilon)^2+1.
\]
Since $k,\ell=n/2+O(1)$,
\[
 \sqrt\kappa+\sqrt\upsilon
 =n+\frac{s-2}{2}+O(n^{-1}),
 \qquad \eta=n+O(1).
\]
For large $n$ we have $k,\ell\ge1$.  The polynomial
\[
 \frac{(J-\eta\Id)g}{x^{k-1}(1-x)^{\ell-1}}
\]
equals $(\lambda_n-\eta)x(1-x)-\kappa(1-x)-\upsilon x$. Its discriminant is
$(\lambda_n-\eta-\kappa-\upsilon)^2-4\kappa\upsilon$. For the chosen $\eta$ this simplifies
to
\[
 [\lambda_n-\eta-(\sqrt\kappa+\sqrt\upsilon)^2]
 [\lambda_n-\eta-(\sqrt\kappa-\sqrt\upsilon)^2]
 =-(4\sqrt{\kappa\upsilon}-1)<0
\]
for all large $n$.  Choosing $n=\lfloor cR\rfloor$ with $0<c<1$ makes
$0<\eta<R$ eventually.  This proves the remaining lower bound $1$.
For a nonempty compact parameter set, combine a lower bound at any
one point with \eqref{eq:linear-upper}.
\end{proof}

\begin{theorem}[Computable sufficient cutoffs for algebraic data]\label{thm:effective-cutoff}
For a given compact rectangle $K_0\subset (0,\infty)^2$ with real
algebraic endpoints, an integer $C_{K_0}$ satisfying
\eqref{eq:linear-upper} can be computed by a terminating real-algebraic
procedure.  In particular, for algebraic $a,b>0$ and a nonzero polynomial
$p$ with real algebraic coefficients, a sufficient eventual cutoff for
$p(J_{a,b})$ is computable.  One can also decide whether $p(J_{a,b})$ maps every real polynomial
whose zeros lie in $[0,1]$ to zero or to a polynomial whose zeros lie in
$[0,1]$.
\end{theorem}
\begin{proof}
Conditions (C1)--(C3) are first-order formulas over $\R$ with real
algebraic coefficients.  The formulas use only the variables
$a,b,m,\Lambda,k,\ell,x,r,\eta,\chi$, finitely many polynomial equations and
inequalities, and finite disjunctions for zero endpoint multiplicities.  In particular, there is no variable-length list of input
roots and no quantification over integers inside the formula.

Termination follows in two steps.
\begin{enumerate}
\item For a fixed integer $C$, effective real quantifier elimination
\cite[Chapters 11 and 14]{BPR} decides the fixed-dimensional statement
\begin{equation}\label{eq:QE-certificate}
 \forall(a,b)\in K_0\ \forall \Lambda\ge1\ \forall m\ge C\Lambda:
 \text{(C1)--(C3) hold}.
\end{equation}
\item Test $C=4,5,6,\ldots$ in order. Lemma~\ref{lem:certificate}
guarantees success for every sufficiently large $C$ and gives
\eqref{eq:linear-upper} with $\Lambda=1+R$.
\end{enumerate}
For a given algebraic pair $a,b>0$, choose a compact rectangle with positive algebraic
endpoints containing the pair. A nonzero constant $p$ preserves every degree. If
$p(\lambda)=\sum_{j=0}^d p_j\lambda^j$ with $d\ge1$ and $p_d\ne0$, take
$R=1+\max_{j<d}|p_j/p_d|$ by Cauchy's root bound. Then $N=\lceil C(1+R)\rceil$ suffices for
$p(J)$ to preserve $R_n$ for $n\ge N$. For $0\le n<N$ use the
fixed-degree tests of Section~\ref{sec:distinctions}, allowing zero
and lower degrees. Only these tests use a list of $n$ input roots.
\end{proof}

No numerical value of $C_{K_0}$ is evaluated here; a computed
sufficient value need not be close to the optimal one.

\begin{proposition}[Exact cutoff for real-rooted $p$ in the Legendre case]\label{prop:explicit-scalar}
Let $a=b=1$ and $R\ge0$. For an integer $m\ge1$, the operator
$p(J_{1,1})$ preserves $E_{m+1}$ for every nonzero real polynomial
$p$ whose zeros lie in $[-R,R]$ if and only if
\[
 m\ge\max\left\{1,\left\lceil R-\frac12+\sqrt{R^2+\frac14}\right\rceil\right\}.
\]
\end{proposition}
\begin{proof}
For $a=b=1$, the sum $1/(2k+1)+1/(2m-2k+1)$ is convex and symmetric
in $k$. Its coefficient in \eqref{eq:taurewrite} is negative,
so $\tau_{m,k}$ is minimized at $k=0,m$ and
$\tau_m^*=m(m+1)/(2m+1)$. By Theorem~\ref{lem:scalar}, the required
condition is $m(m+1)/(2m+1)\ge R$. Solving this inequality for
$m\ge1$ gives the assertion.
\end{proof}

\begin{corollary}[Eventual preservation after the Legendre low-degree failure]\label{cor:legendre-recovery}
Let $T=J_{1,1}(J_{1,1}-5\Id)$.  Then $T$ fails interval
preservation in low degree, as in Br\"and\'en--Shapiro's Legendre example~\cite[Proposition~8.1]{BrandenShapiro}, but
\[
 TE_{m+1}\subseteq E_{m+1}
 \qquad(m\ge10).
\]
The number $10$ is a sufficient cutoff for this particular operator.
\end{corollary}
\begin{proof}
In the Legendre example of Br\"and\'en and Shapiro
\cite[Eq.~(29) and Proposition~8.1]{BrandenShapiro}, the substitution
$t=2x-1$ gives $T=J_{1,1}(J_{1,1}-5\Id)$. Then
$Tx^2=6x^2-12x+4$ has a zero at $1+1/\sqrt3$, proving failure in
degree two.
The polynomial $p(\lambda)=\lambda(\lambda-5)$ has real zeros in
$[-5,5]$.  Proposition~\ref{prop:explicit-scalar} with $R=5$ gives the
eventual-preservation claim.
\end{proof}

\begin{corollary}[Positive shifts and exponential factors do not increase the cutoff]\label{cor:positive-factors}
Fix $a,b>0$, a nonzero real polynomial $p$, and
\[
 \Phi(\lambda)=C e^{t\lambda}\prod_j(1+\lambda/s_j),
 \qquad C\in\R\setminus\{0\},\quad t\ge0,\quad s_j>0,
\]
where the product is finite or countably infinite and $\sum_j s_j^{-1}<\infty$.
The summability assumption ensures that $\Phi$ is entire.
Let $n_0$ be a cutoff from Theorem~\ref{thm:main} for $p(J_{a,b})$. For every $\Phi$ as
above and every $n\ge n_0$, the polynomials $\Phi(J)p(J)x^n$ and $\Phi(J)p(J)x^{n+1}$ have
degrees $n$ and $n+1$, respectively, and all their zeros lie in $[0,1]$.
Every nontrivial real linear combination of the two is real-rooted and has
at most one zero outside $[0,1]$.
\end{corollary}
\begin{proof}
For $c>0$, Theorem~\ref{lem:scalar} with $\eta=-c$ gives
preservation of $E_{m+1}$ by $J+c\Id$ for every $m\ge1$.
It also preserves $E_1$, since the multipliers in degrees zero and
one are $c$ and $c+s$. On each finite
Jacobi spectrum,
\[
 e^{tJ}=\lim_{M\to\infty}(\Id+tJ/M)^M.
\]
The finite products defining $\Phi(J)$ converge on that spectrum and
$\Phi(\lambda_j)\ne0$ for every $j$. Hence degree and preservation
of the closed classes pass to the limit. For $n\ge n_0$ apply
$\Phi(J)p(J)$ to $x^m$ in $E_{m+1}$ for $m=n,n+1$. Both images
have exact degree $m$ and all finite zeros in $I$, since one root
is at infinity. The pencil assertion follows by applying the same
operator to $(x-\beta)x^n$ for $\beta\in\R$.
\end{proof}

\paragraph{Strict interlacing.}
For $n\ge\max\{1,n_0\}$ the two polynomials in Corollary~\ref{cor:positive-factors} have
simple zeros in $(0,1)$ and strictly interlace if $t>0$ or the product is infinite. 
For $t>0$ apply $e^{\epsilon J}$ to both outputs, $|\epsilon|<t$.
Its derivative at zero is $J$. For an infinite product, the convergence of
$\sum_j s_j^{-1}$ implies $s_j\to\infty$. Put
\[
 U_{j,\epsilon}=(\Id+(1+\epsilon)J/s_j)(\Id+J/s_j)^{-1}.
\]
Then
\[
 s_j\left.\partial_\epsilon U_{j,\epsilon}\right|_{\epsilon=0}
 =s_jJ(s_j\Id+J)^{-1}\to J.
\]
Only the selected factor is inverted. Replacing $s_j$ by
$s_j/(1+\epsilon)$ preserves summability.
For either perturbation and both signs of small $\epsilon$,
Corollary~\ref{cor:positive-factors} gives exact
degrees and zeros in $I$ for the perturbed pair.
Every nontrivial real linear combination is real-rooted.
On $\R_{\le n+1}[x]$ the span of the derivatives is
closed, so it contains $J$. Thus \cite[Lemma~5.2]{JinSharpSamples} applies.

\section{Fourth-order operators beyond polynomial functional calculus}\label{sec:mixed}
Put $A=x(x-1)$ and consider
\begin{equation}\label{eq:general-fourth-order}
 T=A^2D_x^4+q_3(x)D_x^3+q_2(x)D_x^2+q_1(x)D_x+q_0,
 \qquad q_j\in\R[x],\quad \deg q_j\le j\quad(0\le j\le3).
\end{equation}
We write $q_4=A^2$. Let $F_4$ be the eight-dimensional affine space
in which
\begin{equation}\label{eq:forced-third-order}
 q_3(0)=q_3(1)=0.
\end{equation}
The free coefficients in $q_3,q_2,q_1,q_0$ number $2,3,2,1$,
respectively. Set
\begin{equation}\label{eq:endpoint-data}
 \gamma_0=q_3'(0),\qquad \gamma_1=q_3'(1),\qquad
 \delta_0=q_2(0),\qquad \delta_1=q_2(1).
\end{equation}
Equivalently, the coefficients $q_3,q_2$ have the form
\[
 q_3=A\{-\gamma_0+(\gamma_0+\gamma_1)x\},\qquad
 q_2=\delta_0(1-x)+\delta_1x+cA
\]
for some $c\in\R$.
Write $U_4\subset F_4$ for the open set defined by
\begin{equation}\label{eq:strict-endpoint-region}
 \gamma_i>0,\qquad \delta_i>0,\qquad
 \gamma_i^2>4\delta_i\qquad(i=0,1).
\end{equation}
Under $x=\varepsilon y$ at $i=0$ or
$x=1-\varepsilon y$ at $i=1$, the rescaled operator
$\varepsilon^2T$ for $T\in F_4$ converges as $\varepsilon\downarrow0$ to
\[
 y^2D_y^4+\gamma_i yD_y^3+\delta_iD_y^2.
\]
The condition $q_3(i)=0$ removes the term of order
$\varepsilon^{-1}$. At $i=1$, the signs from
$q_3(1-\varepsilon y)$ and $D_x^3$ cancel.
When referring to sets of operators we take interiors relative to $F_4$.

\begin{theorem}[A fourth-order coefficient criterion]\label{thm:coefficient-criterion}
The following assertions hold.
\begin{enumerate}
\item If an operator \eqref{eq:general-fourth-order} is eventually
interval-preserving, then $q_3(0)=q_3(1)=0$, so it belongs to $F_4$,
and
\begin{equation}\label{eq:weak-endpoint-region}
 \gamma_i\ge0,\qquad \delta_i\ge0,\qquad
 \gamma_i^2\ge4\delta_i\qquad(i=0,1).
\end{equation}
\item Every $T\in U_4$ preserves $E_{m+1}$ for all
sufficiently large integers $m$.  One cutoff works uniformly when the coefficients
range over a compact subset of $U_4$.
\item In $F_4$, the set of eventual interval preservers and the set
of operators that preserve $E_{m+1}$ for all sufficiently large integers $m$
both have interior $U_4$.
\end{enumerate}
\end{theorem}
Theorem~\ref{thm:coefficient-criterion} does not classify all operators on the boundary of
the region \eqref{eq:weak-endpoint-region} in $F_4$.  For example, $A^2D_x^4$ lies on the boundary and preserves $[0,1]$ in every
degree $n\ge4$. On the other hand, for every $\varepsilon>0$ and $n\ge4$,
\[
 (A^2D_x^4+\varepsilon D_x)x^n
 =x^{n-2}\big((n)_4(x-1)^2+\varepsilon nx\big).
\]
The discriminant of the quadratic factor is
\[
 \varepsilon^2n^2-4\varepsilon n(n)_4,
\]
which is negative for all sufficiently large $n$. Thus eventual interval
preservation can fail on the boundary even when the endpoint data remain
unchanged.

\subsection{Necessary endpoint conditions}
For $n\ge4$ write
\[
 T[(x-1)^n]=(x-1)^{n-4}Q_n(x),\qquad
 Q_n(x)=\sum_{j=0}^4(n)_jq_j(x)(x-1)^{4-j}.
\]
If $T$ is eventually interval-preserving, then for all sufficiently large
$n$, the polynomial $Q_n$ has exact degree four and every zero of $Q_n$ lies
in $I$.  On compact
subsets of the complex $y$-plane,
\[
 n^{-3}Q_n(y/\sqrt n)\longrightarrow y^2-q_3(0).
\]
The limit has only nonnegative zeros by Rouch\'e's theorem, so
$q_3(0)=0$. Reflection with input $x^n$ gives $q_3(1)=0$.
Using $q_3(x)=\gamma_0x+O(x^2)$ at the smaller scale gives
\[
 n^{-2}Q_n(y/n)\longrightarrow y^2-\gamma_0y+\delta_0.
\]
Again both roots are nonnegative, giving \eqref{eq:weak-endpoint-region}
at zero. Reflection gives the conditions at one and completes part (1)
of Theorem~\ref{thm:coefficient-criterion}.

\subsection{\texorpdfstring{A cubic estimate for common zeros of $Tg$ and $T(xg)$}{A cubic estimate for common zeros of Tg and T(xg)}}
Write $D_t=\dd/\dd t$. For $0<\xi<1$ put $p_\xi(t)=\sum_{j=0}^4q_j(\xi)t^j$.
For $g(\xi)\ne0$, put
\[
 F_{\xi,g}(t)=
 \prod_{r\in Z(g)}
 \left(1+\frac{D_t}{\xi-r}\right)p_\xi(t).
\]
The same factors act on $p_\xi'$ to give $F_{\xi,g}'$.
For $r\in I$, $|(\xi-r)^{-1}|\ge1$.

\begin{lemma}[A uniform real-rootedness estimate for cubics]\label{lem:coefficient-cubic}
Let $Q$ be a real cubic with nonzero leading coefficient.  There is an
integer $M(Q)$ such that
\[
 \prod_{i=1}^M(1+z_iD_t)Q(t)
\]
has three distinct real zeros whenever $M\ge M(Q)$ and
$z_i\in\R$, $|z_i|\ge1$.  The threshold $M(Q)$ can be chosen uniformly when the monic cubic
coefficients range over a compact set. If a real cubic $P$ has three
distinct real zeros, then so does $P+zP'$ for every $z\in\R$.
\end{lemma}
\begin{proof}
Translation and division by the leading coefficient reduce to
$Q(t)=t^3+pt+q$. Put $S_j=\sum_i z_i^j$. Then
\begin{equation}\label{eq:coefficient-cubic-update}
 \left(\prod_{i=1}^M(1+z_iD_t)Q\right)(t-S_1)
 =t^3+(p-3S_2)t+q+2S_3.
\end{equation}
On cubics $D_t^4=0$, so the logarithm of each $1+z_iD_t$ terminates after the cubic term.
The factors commute, giving
$\prod_i(1+z_iD_t)=\exp(S_1D_t-S_2D_t^2/2+S_3D_t^3/3)$.  By Cauchy--Schwarz and
$2z_i^2z_j^2\ge z_i^2+z_j^2$,
\[
 S_3^2\le S_2\sum_i z_i^4,\qquad
 S_2^2-\sum_i z_i^4\ge(M-1)S_2.
\]
Thus $S_2^3-S_3^2\ge(M-1)S_2^2$.  The discriminant of
\eqref{eq:coefficient-cubic-update} is positive precisely when
\[
 (S_2-p/3)^3-(S_3+q/2)^2>0.
\]
Using $|S_3|\le S_2^{3/2}$ and $S_2\ge M$,
the left-hand side is bounded below by
\[
 (M-1-|p|)S_2^2-|q|S_2^{3/2}-|p|^3/27-q^2/4,
\]
which is positive, for example, when
$M>1+|p|+|q|+|p|^3/27+q^2/4$. For $z\ne0$ the final assertion follows
as in Lemma~\ref{lem:gap}. The equation $P'/P=-1/z$ has one simple
solution in each bounded gap and one in an exterior interval. For
$z=0$ the assertion is immediate.
\end{proof}

\begin{lemma}[Common interior zeros and division by a linear factor]\label{lem:coefficient-interior}
Uniformly for $T$ in a compact subset of $U_4$,
there is an integer $N$ such that $F_{\xi,g}'$
has three distinct real zeros for every
real-rooted polynomial $g$ of degree at least $N$
with at most one zero outside $I$, whenever
$\xi\in(0,1)$ and $g(\xi)\ne0$.

Consequently, if $g$ is real-rooted, has degree at least $N+4$,
and has at most one zero outside $I$, then a common zero $\xi\in(0,1)$
of $Tg$ and $T(xg)$ cannot be a zero of $g$ of multiplicity
$1,2,3,$ or $4$.  If $g(\xi)\ne0$ and
$Tg(\xi)=T(xg)(\xi)=0$, then
\[
 T\bigl(g/(x-r)\bigr)(\xi)\ne0
\]
for every labelled zero $r$ of $g$.
\end{lemma}
\begin{proof}
Near zero,
\[
 \xi p_{\xi}'(u/\xi)\longrightarrow
 u(4u^2+3\gamma_0u+2\delta_0).
\]
As $\xi\uparrow1$, \[ (1-\xi)p_\xi'\bigl(u/(1-\xi)\bigr)\longrightarrow u(4u^2-3\gamma_1u+2\delta_1). \] Both limits have three simple real zeros since $\delta_i>0$ and $9\gamma_i^2-32\delta_i>0$ for $i=0,1$. This property is open in the real coefficients. The rescaled coefficients extend continuously to the endpoints, so compactness gives fixed neighborhoods of both endpoints where $p_\xi'$ has three simple real zeros.  Let $M$ be a common threshold from
Lemma~\ref{lem:coefficient-cubic} for the monic
cubics $p_\xi'/(4A(\xi)^2)$ on the remaining
compact subinterval. Take $N=M+1$.
Then $g$ has at least $M$ zeros in $I$, counted with multiplicity.
Near either endpoint start with $p_\xi'$ and apply the last assertion of
Lemma~\ref{lem:coefficient-cubic} once for each root of $g$. On the middle
subinterval use the first assertion for the roots in $I$, then the last assertion for the
possible exterior root.
This proves the first assertion.

For $g=(x-\xi)^e h$ with $h(\xi)\ne0$, Leibniz's rule gives
\[
 \frac{Tg(\xi)}{h(\xi)}
 =\sum_{j=e}^4 q_j(\xi)(j)_e\frac{h^{(j-e)}(\xi)}{h(\xi)}
 =F_{\xi,h}^{(e)}(0).
\]
The last equality follows by substituting $D_t$ for $z$ in
$h(\xi+z)/h(\xi)=\prod_{r\in Z(h)}(1+z/(\xi-r))$.
Replacing $g$ by $(x-\xi)g$ gives $[T,x]g(\xi)/h(\xi)=F_{\xi,h}^{(e+1)}(0)$.
In particular, for $e=0$,
\begin{equation}\label{eq:coefficient-evaluation}
 F_{\xi,g}(0)=\frac{Tg(\xi)}{g(\xi)},
 \qquad
 F_{\xi,g}'(0)=\frac{[T,x]g(\xi)}{g(\xi)}.
\end{equation}
For $1\le e\le4$ a common zero would give
$F_{\xi,h}^{(e)}(0)=F_{\xi,h}^{(e+1)}(0)=0$. For $e<4$ this contradicts
the simplicity of the roots of $F_{\xi,h}'$ and its successive
nonconstant derivatives by Rolle's theorem. For $e=4$ it contradicts
$q_4(\xi)\ne0$.

For the last assertion, write $g_r=g/(x-r)$ and
$z=(\xi-r)^{-1}$.  The identity
$F_{\xi,g}=F_{\xi,g_r}+zF_{\xi,g_r}'$ shows that
$F_{\xi,g_r}(0)=0$, together with the two equations in
\eqref{eq:coefficient-evaluation}, would force
$F_{\xi,g_r}'(0)=F_{\xi,g_r}''(0)=0$.  This contradicts the first part of
the lemma.
\end{proof}

\subsection{The endpoint model and root clusters}
For $\gamma,\delta>0$ with $\gamma^2>4\delta$, set
\begin{equation}\label{eq:coefficient-endpoint-model}
 P_{\gamma,\delta}^{(4)}
 =y^2D_y^4+\gamma yD_y^3+\delta D_y^2.
\end{equation}
For $\gamma=2(a+1)$ and $\delta=a(a+1)$, this is the Jacobi endpoint
operator $P_a^{(4)}$ used in Section~3.

\begin{lemma}[The endpoint model]\label{lem:coefficient-endpoint-model}
The operator $P_{\gamma,\delta}^{(4)}$ sends a real-rooted polynomial to a real-rooted
polynomial or to zero. If all input zeros are nonnegative, the same holds for the zeros
of any nonzero output. For a real-rooted polynomial of degree at least two, the following
multiplicity statements hold. At a nonzero multiple output zero of
multiplicity $\mu\ge2$, the input has multiplicity exactly $\mu+4$.
At zero, an input zero of multiplicity $e\ge2$ gives output multiplicity
$e-2$; conversely, a multiple output zero of multiplicity $\mu\ge2$ at zero
is inherited from an input zero of multiplicity $\mu+2$.

If $P$ is a nonzero real-rooted polynomial and
\[
 P_{\gamma,\delta}^{(4)}(e^{-y}P(y))=e^{-y}H(y),
\]
then $H$ is real-rooted.  Every nonzero multiple zero of $H$ is inherited
from a zero of $P$ with multiplicity four larger.
\end{lemma}
\begin{proof}
Replacing $D_y$ by $-w$ gives the symbol
$w^2((yw)^2-\gamma yw+\delta)$. Both roots of $t^2-\gamma t+\delta$
are positive, whereas $yw$ cannot be positive real when $y,w$ lie
in the open upper half-plane. By \cite[Theorem~1.3]{BBweyl}, the
operator preserves real-rootedness or gives zero. For $e\ge2$,
\begin{equation}\label{eq:coefficient-indicial}
 P_{\gamma,\delta}^{(4)}y^e
 =e(e-1)\bigl((e-2)(e-3)+\gamma(e-2)+\delta\bigr)y^{e-2}.
\end{equation}
The multipliers are positive. If the input zeros are nonnegative, the
nonzero coefficients after $y\mapsto-y$ have one sign, and so do those
of the transformed output. Formula~\eqref{eq:coefficient-indicial}
also gives $\ord_0(P_{\gamma,\delta}^{(4)}P)=\ord_0 P''$ for $\deg P\ge2$.
A multiple zero of $P''$ is inherited through both differentiations.

For $\lambda=0,1$ put $D_\lambda=D_y-\lambda$, $G=D_\lambda^2P$ and
\[
 H=e^{\lambda y}P_{\gamma,\delta}^{(4)}(e^{-\lambda y}P)
 =y^2D_\lambda^2G+\gamma yD_\lambda G+\delta G.
\]
For $\lambda=1$, apply the polynomial assertion to $(1-y/M)^MP(y)$.
The images converge locally uniformly to $e^{-y}H$ by convergence of
the first four derivatives. The term $y^2D_1^4P$ gives the leading
term of $H$, so Hurwitz's theorem gives real-rootedness.

In either case the conclusion holds on the open parameter region.
At a multiple zero $\xi\ne0$ of $H$, vary $\gamma$ and $\delta$
separately in Lemma~\ref{lem:tangent}. Then $D_\lambda G(\xi)=G(\xi)=0$,
and $H(\xi)=0$ gives $D_\lambda^2G(\xi)=0$. Thus $G$ has order at
least three. By the logarithmic derivative argument of Lemma~\ref{lem:gap},
$P$ has order $v\ge5$ there. Only $y^2D_\lambda^4P$ contributes to
order $v-4$, proving the assertion.
\end{proof}

\begin{corollary}[No common positive zero in the endpoint model]\label{cor:coefficient-endpoint-common-zero}
For every integer $k\ge0$, the two functions
\[
 P_{\gamma,\delta}^{(4)}(y^ke^{-y}),
 \qquad
 P_{\gamma,\delta}^{(4)}(y^{k+1}e^{-y})
\]
have no common zero on $(0,\infty)$.
\end{corollary}
\begin{proof}
Every positive zero of the polynomial factor of the first function is
simple by Lemma~\ref{lem:coefficient-endpoint-model}.  Write $f,g$ for the two functions in the order displayed. If both vanish at $\zeta>0$, then
$f'(\zeta)\ne0$. With $\beta=g'(\zeta)/f'(\zeta)$, the function $g-\beta f$ has a multiple
zero at $\zeta$, although $(y-\beta)y^k$ has multiplicity at most one there. This
contradicts Lemma~\ref{lem:coefficient-endpoint-model}.
\end{proof}

\begin{lemma}[Endpoint clusters under strict endpoint inequalities]\label{lem:coefficient-endpoint-clusters}
Let $T_j$ range in a compact subset of $U_4$ and converge coefficientwise.
Let $f_j\in\R[x]$ be polynomials of one fixed degree.  Suppose that exactly
$e\ge4$ real zeros of $f_j$, counted with multiplicity, converge to zero,
while all other zeros stay a fixed positive distance from zero.  Then the
$e-2$ zeros of $T_jf_j$ converging to zero are real for all sufficiently
large $j$.  Reflection gives the same conclusion at one.
\end{lemma}
\begin{proof}
Let $\gamma_0,\delta_0$ be the data in \eqref{eq:endpoint-data} for
$\lim T_j$. Apply the proof of Lemma~\ref{lem:cluster} with $B=P_{\gamma_0,\delta_0}^{(4)}$
in place of $P_a^{(4)}$. Indeed, under
$x=\varepsilon_j y$ the coefficients of $\varepsilon_j^2T_j$ converge
to those of $B$ by \eqref{eq:endpoint-data}. Formula~\eqref{eq:coefficient-indicial}
gives the required nonzero term of degree $e-2$, and
Lemma~\ref{lem:coefficient-endpoint-model} gives real-rootedness and
both multiplicity assertions. Only the roots tending to zero need be
real. Reflection interchanges the endpoint data.
\end{proof}

\subsection{The remaining boundary configurations}
\begin{lemma}[Pure powers and inputs $x^k(1-x)^\ell$]\label{lem:coefficient-configurations}
Uniformly on compact subsets of $U_4$, for all sufficiently large
$n$:
\begin{enumerate}
\item $T[(x-r)^n]$ has no multiple zero in
$(0,1)\setminus\{r\}$, for any $r\in[0,1]$;
\item if $g=x^k(1-x)^\ell$, $k,\ell\in\mathbb Z_{\ge0}$ and $k+\ell=n$, then
$Tg$ and $T(xg)$ have no common zero in $(0,1)$.
\end{enumerate}
\end{lemma}
\begin{proof}
For part (1) apply the calculation in Lemma~\ref{lem:pure} with
$c_j=q_j$ for $j<4$. The two endpoint hypotheses are exactly
\eqref{eq:strict-endpoint-region}.

For part (2), suppose there are counterexamples with $k+\ell\to\infty$. Pass to a
subsequence on which the operators converge in the given compact set, and use
$\gamma_i,\delta_i$ for the endpoint data of the limit. Put $m=k+\ell$, $\Delta=x(1-x)$, and
\[
 G_T=\Delta\frac{[T,x]g}{g}.
\]
Thus $G_T=2G$ in the special case of \eqref{eq:certificate-UW}. $G_T$ extends to a polynomial of degree at
most three.
Indeed, $[T,x]g=4A^2g'''+3q_3g''+2q_2g'+q_1g$. Since $q_3$ is divisible by $A$,
multiplication by $\Delta$ removes all endpoint poles after division by $g$. As
$x\to\infty$, $g^{(j)}/g=O(x^{-j})$, so the resulting polynomial has degree at most
three.  A common zero of $Tg$
and $T(xg)$ in $(0,1)$ must be a common zero of $G_T$ and $Tg/g$.
If
$k,\ell\to\infty$, put $x_0=k/m$, $\Delta_0=x_0(1-x_0)$,
$\sigma=\sqrt{\Delta_0/m}$ and $x=x_0+\sigma t$.
The bounds $\sigma/x_0\le k^{-1/2}$ and
$\sigma/(1-x_0)\le\ell^{-1/2}$ give
\[
 \frac{\dd}{\dd t}\log g(x_0+\sigma t)
 =-\frac{\Delta_0t}{\Delta(x_0+\sigma t)}\to-t
\]
in $C^3$ on bounded $t$-intervals. Hence
$\sigma^3g'''/g\to3t-t^3$ and
$\sigma^4g^{(4)}/g\to t^4-6t^2+3$.

Since $q_3=O(\Delta)$, its normalized contribution is
$O((m\Delta_0)^{-1/2})$. The second-order contribution is
$O((m\Delta_0)^{-1})$, and the lower-order terms are smaller.
The same bounds hold for the normalized commutator.
As $m\Delta_0\to\infty$ and $\Delta/\Delta_0\to1$, we obtain
\[
 \frac{Tg/g}{m^2}\longrightarrow t^4-6t^2+3,
 \qquad
 \frac{G_T(x_0+\sigma t)}{4m^{3/2}\Delta_0^{3/2}}
 \longrightarrow3t-t^3.
\]  The coefficients of the normalized cubic converge and its limiting leading
coefficient is nonzero, so all zeros of $G_T(x_0+\sigma t)$ remain bounded in
the $t$-variable.  Since $3t-t^3$ and $t^4-6t^2+3$ have no common zero,
$Tg$ and $[T,x]g$ cannot vanish together in this case for sufficiently
large $m$.

Otherwise, after reflection and a subsequence, $k$ is fixed and $x=y/m$.
Under this change of variable,
\[
 L_m=\sum_{j=0}^4m^{j-2}q_j(y/m)D_y^j
 \longrightarrow P_{\gamma_0,\delta_0}^{(4)},
 \qquad
 m^kg(y/m)=y^k(1-y/m)^{m-k}\longrightarrow y^ke^{-y}.
\]
The operator coefficients converge coefficientwise, and the input converges
locally uniformly together with its first four derivatives with respect to $y$.
Since $y=mx$,
$[L_m,y](g(\cdot/m))(y)=m^{-1}([T,x]g)(y/m)$. Using $m\Delta(y/m)=y(1-y/m)$, we obtain locally uniformly for $y>0$
\begin{align*}
 \frac{(Tg)(y/m)}{m^2g(y/m)}
 &\longrightarrow
 \frac{P_{\gamma_0,\delta_0}^{(4)}(y^ke^{-y})}{y^ke^{-y}},\\
 G_T(y/m)&\longrightarrow
 y\frac{[P_{\gamma_0,\delta_0}^{(4)},y](y^ke^{-y})}{y^ke^{-y}}.
\end{align*}
Since $G_T(y/m)$ has degree at most three, the second convergence is also
coefficientwise.
To compute the highest and lowest coefficients, use
$[P_{\gamma_0,\delta_0}^{(4)},y]=4y^2D_y^3+3\gamma_0yD_y^2+2\delta_0D_y$ and apply it to
$y^ke^{-y}$.
The cubic in the second limit has leading coefficient $-4$.  For $k\ge1$ its constant coefficient is
\[
 k\{4(k-1)(k-2)+3\gamma_0(k-1)+2\delta_0\}>0.
\]
For $k=0$, the exact polynomial $G_T$ has a factor $x$, and
\[
 \frac{G_T(y/m)}{y}
 \longrightarrow -4y^2+3\gamma_0y-2\delta_0
\]
coefficientwise.  The limiting constant is $-2\delta_0\ne0$.
Thus the zeros of $G_T(y/m)$ when $k\ge1$, and of $G_T(y/m)/y$ when $k=0$,
remain bounded and bounded away from zero in the $y$-variable.  Any sequence
of common zeros would therefore have a subsequence tending to a positive
finite limit, contradicting Corollary~\ref{cor:coefficient-endpoint-common-zero}.
 
\end{proof}

\begin{lemma}[Exterior signs and preservation of degree]\label{lem:coefficient-exterior}
Uniformly on compact subsets of $U_4$, for all sufficiently large
$m$ and every $g\in R_m$,
\[
 \frac{Tg(x)}{g(x)}>0\qquad(x\in\R\setminus I).
\]
If $g(0)\ne0$, then
\[
 \frac{Tg(0)}{g(0)}>0,
 \qquad
 \frac{[T,x]g(0)}{g(0)}<0.
\]
If $g(1)\ne0$, then
\[
 \frac{Tg(1)}{g(1)}>0,
 \qquad
 \frac{[T,x]g(1)}{g(1)}>0.
\]
The diagonal entries of $T$ corresponding to $x^m$ and $x^{m+1}$ in the
monomial basis are positive.
\end{lemma}
\begin{proof}
By the representation of $q_3$ at the start of Section~\ref{sec:mixed},
$q_3(x)<0$ for $x<0$ and $q_3(x)>0$ for $x>1$.
For $x=-v<0$, put $t_i=(v+r_i)^{-1}>0$ for the zeros $r_i\in I$ of $g$.
Set $H_0=1$ and
\[
 H_j=(-1)^j\frac{g^{(j)}}g
 =j!\sum_{1\le i_1<\cdots<i_j\le m}t_{i_1}\cdots t_{i_j}
 \qquad(1\le j\le m).
\]
Each product of $j$ distinct $t_i$ can be extended in $m-j$ ways, and each added factor
is at least $1/(1+v)$. Each product of $j+1$ factors is counted $j+1$ times. Multiplying
by $j!$ gives
\begin{equation}\label{eq:exterior-H-recursion}
 H_{j+1}\ge\frac{m-j}{1+v}H_j\qquad(0\le j<m).
\end{equation}
Since $A>0$ outside $I$, the fourth-order term is positive and the
third-order term $q_3g'''/g$ is also positive.  By compactness, $\delta_0=q_2(0)$ is bounded away from zero and $q_2'$ is uniformly bounded on $[-1,0]$. Choose $0<\varepsilon\le1$, independent of $T$, so that $q_2(-v)\ge\delta_0/2$ for $0\le v\le\varepsilon$. For $0<v\le\varepsilon$, \eqref{eq:exterior-H-recursion} gives $H_1/H_2=O(m^{-1})$ and
$1/H_2=O(m^{-2})$ uniformly. Since $q_2$ is bounded below by a positive constant, its term
dominates the first- and zeroth-order terms.  For $v\ge\varepsilon$, we have $A(-v)^2=v^2(1+v)^2\ge(\varepsilon/(1+\varepsilon))^2(1+v)^4$. Iterating
\eqref{eq:exterior-H-recursion} gives $H_j/H_4\le (1+v)^{4-j}/(m-j)_{4-j}$ for $0\le j<4$.
Since $|q_j(-v)|\le C(1+v)^j$, we obtain $|q_j(-v)|H_j/(A(-v)^2H_4)=O(m^{j-4})$ uniformly
there.  The same argument applies on $(1,\infty)$, where both $q_3(x)$ and
$g'''/g$ are positive.

At zero assume $g(0)\ne0$ and put $s_1=\sum_i r_i^{-1}\ge m$.  Then
$g''(0)/g(0)\ge(m-1)s_1$, and $q_3(0)=A(0)=0$, so
\[
 \frac{Tg(0)}{g(0)}
 =\delta_0\frac{g''(0)}{g(0)}-q_1(0)s_1+q_0>0,
 \qquad
 \frac{[T,x]g(0)}{g(0)}
 =q_1(0)-2\delta_0s_1<0.
\]
Reflection gives the two signs at one.  The coefficient of $x^m$ in
$T(x^m)$ is $m^4+O(m^3)$, uniformly on compact coefficient sets.
\end{proof}

\begin{lemma}[Inputs with a simple zero at infinity]\label{lem:coefficient-infinity}
Suppose $T$ in \eqref{eq:general-fourth-order} preserves $E_{m+1}$ and $g\in R_m$.
At a multiple real zero $\xi$ of $Tg$ one has $T(xg)(\xi)=0$. If the
degree-$m$ diagonal entry is nonzero, infinity remains a simple zero.
\end{lemma}
\begin{proof}
Take $(c,d)=(0,1)$ in the variation after Lemma~\ref{lem:tangent}.
The extra root of $(1+ux)g$ is $-1/u$, outside $I$ for small $u\ne0$.
The diagonal condition gives $\deg Tg=m$.
\end{proof}

\begin{lemma}[Low endpoint multiplicities for general fourth-order operators]
\label{lem:coefficient-low-endpoint}
Let a coefficient path in $U_4$ reach the endpoint of its initial interval
of preservation of $E_{m+1}$, where its operator still preserves that class.  Uniformly on compact subsets of
$U_4$ and in all sufficiently large degrees, a multiple output zero at either
endpoint cannot arise there from input
multiplicity $e\le3$.  This includes inputs of degree $m+1$ with or without an exterior
root and the degree-$m$ case with one simple zero at infinity.
\end{lemma}
\begin{proof}
At zero use the affine-factor variation in the proof of Lemma~\ref{lem:low-endpoint}. For $e=0,1$
the common-zero equations give $T(xh)(0)=0$ with $h\in R_{m-e}$
and $h(0)\ne0$, contradicting the commutator sign in
Lemma~\ref{lem:coefficient-exterior} at degree $m-e$.
For $e=2,3$, write the full input as $f=x^eh$ with $h(0)\ne0$.
The endpoint expansions and \eqref{eq:coefficient-indicial} give
$\ord_0(Tf)=e-2$. Reflect at one.
\end{proof}

\begin{proof}[Proof of parts (2) and (3) of
Theorem~\ref{thm:coefficient-criterion}]
Fix a compact subset $K_1$ of $U_4$. Join every operator in $K_1$ to
$J_{1,1}^2$ through one compact family contained in $U_4$, using
the coefficient representations at the start of Section~\ref{sec:mixed}.
For $T\in K_1$ and $t\in[0,1]$, put
\[
 \gamma_i(t)=4(1-t)+t\gamma_i,
 \qquad
 \delta_i(t)=\gamma_i(t)^2
 \left(\frac{1-t}{8}+t\frac{\delta_i}{\gamma_i^2}\right).
\]
Interpolate $c,q_1,q_0$ linearly from
$14,4x-2,0$, respectively, to their values in $T$,
and recover $q_2,q_3$ from the coefficient representations above. At $t=0$ this
gives $J_{1,1}^2$ with $q_2=2+14A$. The entire family is a continuous image of $K_1\times[0,1]$ in $U_4$, hence
compact. By Theorem~\ref{lem:scalar} with $\eta=0$ and composition,
$J_{1,1}^2$ preserves $E_{m+1}$ for every integer $m\ge1$.

Fix $m\ge5$ large enough for these estimates on the whole family.
Lemma~\ref{lem:coefficient-exterior} gives the exterior conditions
after Lemma~\ref{lem:tangent}. Thus failure of preservation would
give, by Lemma~\ref{lem:projective-boundary}, a nonreal pair tending
to a multiple zero $\xi\in I$ of a limiting image $Tf$.

At the endpoints apply Lemmas~\ref{lem:coefficient-low-endpoint}
and \ref{lem:coefficient-endpoint-clusters}. At an interior input zero of order $e\ge4$,
the local zero-count argument in the proof of
Theorem~\ref{thm:blocks} excludes the pair,
since the leading coefficient is again $A^2$.
For $1\le e\le3$ take the affine factor nonzero at $\xi$, using
Lemma~\ref{lem:coefficient-infinity} at infinity. The resulting
common zero contradicts Lemma~\ref{lem:coefficient-interior}.
If $f(\xi)\ne0$, the last assertion of that lemma permits the
reduction after Lemma~\ref{lem:tangent}. The two parts of
Lemma~\ref{lem:coefficient-configurations} exclude the pure power
and the common zero for $x^k(1-x)^{m-k}$, respectively.

For part (3), eventual preservation of $E_{m+1}$ implies eventual
preservation of $R_m$ by the degree argument after Definition~\ref{def:projective-class}.
Part (1) therefore places both eventual-preservation sets inside the
closed region \eqref{eq:weak-endpoint-region}. The four endpoint coefficients
$\gamma_0,\gamma_1,\delta_0,\delta_1$ vary independently
in $F_4$ by the coefficient representations above.
If $\gamma_i=0$ or $\delta_i=0$, decrease that coordinate slightly. If
$\gamma_i^2=4\delta_i$, increase $\delta_i$ slightly with $\gamma_i$ fixed. In each case we
leave the closed region \eqref{eq:weak-endpoint-region} by an arbitrarily small
perturbation in $F_4$. Thus the interior of this region in $F_4$ is exactly $U_4$.  Part (2) places the open set $U_4$ inside both preservation sets.
Their relative interiors in $F_4$ are therefore exactly $U_4$.
\end{proof}

\subsection{Consequences and examples}
\begin{corollary}[Products of two shifted Jacobi operators plus a scalar]\label{cor:mixed-family}
Let $a,b,c,d>0$ and let $\eta,\theta,\chi\in\R$.  Then
\[
 (J_{c,d}-\theta\Id)(J_{a,b}-\eta\Id)+\chi\Id
\]
is eventually interval-preserving.  One cutoff works on compact subsets of
these seven parameters.
\end{corollary}
\begin{proof}
The coefficient of $D_x^3$ is $A\{2A'+(a+b+c+d)x-a-c\}$.
At zero the successive leading multipliers on $x^e$, $e\ge2$, are
$-e(e-1+a)$ and $-(e-1)(e-2+c)$. Comparing their product with
\eqref{eq:coefficient-indicial} and reflecting gives
\[
 \gamma_0=a+c+2,\quad \delta_0=c(a+1),\qquad
 \gamma_1=b+d+2,\quad \delta_1=d(b+1).
\]
Moreover,
\[
 \gamma_0^2-4\delta_0=(a-c)^2+4(a+1)>0,
 \qquad
 \gamma_1^2-4\delta_1=(b-d)^2+4(b+1)>0.
\]
Theorem~\ref{thm:coefficient-criterion} applies.
\end{proof}

\begin{corollary}[Lower-order perturbations of a squared Jacobi operator]\label{cor:coefficient-perturbation}
For $a,b>0$ and arbitrary real $c,u,v,c_0$,
\[
 J_{a,b}^2+cAD_x^2+(ux+v)D_x+c_0\Id
\]
is eventually interval-preserving, uniformly on compact subsets with
$a,b$ bounded away from zero.
\end{corollary}
\begin{proof}
The endpoint data are
$\gamma_0=2(a+1)$, $\delta_0=a(a+1)$ and the corresponding pair with $b$
at one.  Their discriminants are $4(a+1)$ and $4(b+1)$.
\end{proof}

\begin{proposition}[An operator outside the family in Corollary~\ref{cor:mixed-family}]\label{prop:coefficient-example}
Put
\begin{equation}\label{eq:coefficient-example}
 T_*=A^2D_x^4+2A(2x-1)D_x^3+\frac9{10}D_x^2.
\end{equation}
Then $T_*$ is eventually interval-preserving but cannot be written in the
form given in Corollary~\ref{cor:mixed-family} and is not a quadratic
polynomial in $J_{a,b}$ for any $a,b>0$.  Moreover, $T_*x^n$ has
two nonreal zeros for every $3\le n\le28$.
\end{proposition}
\begin{proof}
Here $(\gamma_i,\delta_i)=(2,9/10)$ and $\gamma_i^2-4\delta_i=2/5$,
so Theorem~\ref{thm:coefficient-criterion} applies. In
Corollary~\ref{cor:mixed-family} one has $\gamma_0=a+c+2>2$.
A quadratic in $J_{a,b}$ with leading differential coefficient $A^2$
likewise has $\gamma_0=2(a+1)>2$.

A direct calculation gives
\[
 T_*x^n=n(n-1)x^{n-2}
 \left\{(n-2)(n+1)(x-1)^2+2(n-2)(x-1)+\frac9{10}\right\}.
\]
The quadratic in braces has discriminant
$\frac25(n-2)(n-29)$, which is negative for $3\le n\le28$.
\end{proof}

Following Br\"and\'en and Shapiro~\cite{BrandenShapiro}, call $T=\sum_{j=0}^r Q_j(x)D_x^j$
normalized if $Q_0=0$.

\begin{proposition}[An operator that is not a polynomial in an operator of lower order]\label{prop:irreducible-recovery}
Put
\begin{equation}\label{eq:mixed-example}
 T=
 (J_{1/2,1}-8\Id)(J_{1/2,1/2}+5\Id)+40\Id.
\end{equation}
Then $T$ is normalized, nondegenerate, and exactly solvable.  There are no
polynomial $R$ and differential operator $S$ with polynomial coefficients
for which
\[
 T=R(S),\qquad \deg R\ge2,\qquad0<\operatorname{ord}S<4.
\]
It fails interval preservation on $x^2$ but is eventually interval-preserving.
\end{proposition}
\begin{proof}
The coefficient expansion is
\[
 T=[x(x-1)]^2D_x^4
 +\frac{x(x-1)(13x-6)}2D_x^3
 +\frac{22x^2-19x+3}{4}D_x^2+(x+1)D_x.
\]
Thus
\[
 \gamma_0=3,\quad\delta_0=\frac34,
 \qquad
 \gamma_1=\frac72,\quad\delta_1=\frac32,
\]
and both endpoint discriminants are positive.  Eventual preservation
follows from Theorem~\ref{thm:coefficient-criterion}.  Directly,
\[
 T x^2=\frac{26x^2-15x+3}{2},
\]
whose discriminant is $-87/4$.

Suppose that $T=R(S)$ with $\deg R\ge2$ and
$0<\operatorname{ord}S<4$. Comparing orders gives
$(\deg R,\operatorname{ord}S)=(4,1)$ or $(2,2)$. The former would make
$A^2$ a scalar multiple of a fourth power, impossible at zero.
In the latter case the leading coefficient of $S$ is proportional
to $A$ since its square is proportional to $A^2$. Rescaling $S$ gives
\[
 T=S^2+uS+v\Id,
 \qquad
 S=AD_x^2+b_1(x)D_x+b_0(x).
\]
Comparing the coefficients of $D_x^3$ now gives $2A(A'+b_1)=A(13x-6)/2$, whence $b_1=(5x-2)/4$.  The coefficient of $D_x^2$ is $A(A''+2b_1'+2b_0+u)+b_1(A'+b_1)$. At $x=1$ we have $A(1)=0$, $A'(1)=1$ and $b_1(1)=3/4$. Thus the coefficient of $D_x^2$
would have value $(3/4)(1+3/4)=21/16$, whereas $(22x^2-19x+3)/4$ has value $3/2$ there.
This contradiction rules out the representation.
\end{proof}

This operator does not satisfy the strict eigenpolynomial
interlacing hypothesis of
\cite[Conjecture~6.3]{BrandenShapiro}.
Indeed, $Tx=x+1$ and the formula for $Tx^2$ give the monic eigenpolynomials
\[
 p_1=x+1,\qquad p_2=x^2-\tfrac58x+\tfrac7{104}.
\]
Since $p_2(-1)=22/13>0$, the zero of $p_1$ does not lie between
the zeros of $p_2$.

\section{Centered binomial samples}\label{sec:sampling-application}
Work at unit spacing, replacing $H(u)$ by $H(\delta u)$ for general spacing.
Write $H(u)=u^\epsilon h(u^2)$, with $\epsilon=0,1$ according to parity.
Take $J=J_{3/2,1/2}$ in the even case and $J=J_{1/2,3/2}$ in the odd case.
Each nonzero pair of zeros $\pm\rho$
of $H$ contributes a factor proportional to
$\lambda+1/4-\rho^2$ in $h(\lambda+1/4)$.
A strip bound on $\rho$ leaves $|\rho^2-1/4|$ unbounded, so
Theorem~\ref{thm:linear-cutoff} alone does not give a uniform cutoff.
Purely imaginary pairs give positive shifts.
For four zeros $\pm\alpha\pm i\beta$ with $\alpha>0$ and large $\beta>0$, write the
corresponding operator as $(J+(\Omega-1)\Id)^2+\chi\Id$. Then $\Omega=\beta^2+5/4-\alpha^2$ and
$\chi=4\alpha^2\beta^2$. For fixed $\alpha$, the ratio $\chi/\Omega$ tends to $4\alpha^2$ as
$|\beta|\to\infty$. Thus the bound $\chi\le5\Omega$ in \cite[Proposition~4.7]{JinSharpSamples} cannot
cover arbitrary strip widths. Theorem~\ref{thm:remote-degree-growing-gap} allows
$\chi\le2m\Omega$ for $m=k+\ell$ in the test function $g=x^k(1-x)^\ell$, and
Proposition~\ref{prop:remote-quartet} explains how to choose $m$ from the strip width.

\subsection{A degree-dependent common-zero estimate}
\label{sec:remote-degree-gap}
In this subsection set
\[
 J=J_{1/2,3/2},\qquad
 T_{\Omega,\chi}=\bigl(J+(\Omega-1)\Id\bigr)^2+\chi\Id.
\]
To apply \cite[Theorem~4.5]{JinSharpSamples} we must exclude common
interior zeros of $T_{\Omega,\chi}g$ and $T_{\Omega,\chi}(xg)$.
Reflection gives the other parameter pair.

Let
\[
 k,\ell\in\{0\}\cup[1,\infty),\qquad
 m=k+\ell\ge2,\qquad g(x)=x^k(1-x)^\ell.
\]
The real exponents give a slightly stronger analytic sign statement; the
polynomial application has integer $k,\ell$.  Throughout this subsection,
$0<x<1$.  Put
\[
 \Delta=x(1-x),\qquad d=2(m+1)x-2k-\tfrac12,
\]
\[
 V=(m+\tfrac12)^2+\Omega-\tfrac54
       -\frac{k(k-\tfrac12)}{x}-\frac{\ell(\ell+\tfrac12)}{1-x}.
\]
Substitute $a=1/2$, $b=3/2$, and $\eta=1-\Omega$ into \eqref{eq:gauge}.
The calculation is valid for every real $\chi$ and gives
\begin{equation}\label{eq:remote-gauge-identities}
 u=\frac{T_{\Omega,\chi}g}{g}
  =V^2-\Delta V''+d V'+\chi,
 \qquad
 w=\frac{[T_{\Omega,\chi},x]g}{2g}
  =(V+m+1)d-\Delta V'.
\end{equation}
The common-zero equations are therefore $u=w=0$.

\begin{lemma}[A lower bound for $V^2-\Delta V''$]
\label{lem:remote-two-pole-coercivity}
If $\Omega\ge0$, $m\ge2$, and each endpoint exponent is either zero or at
least one, then
\[
 V^2-\Delta V''
 >\min\{(m/2-1+\Omega)^2,1\}\ge\min\{\Omega^2,1\}.
\]
\end{lemma}
\begin{proof}
If both exponents are nonzero, then
$k(k-\tfrac12)\ge1/2$ and $\ell(\ell+\tfrac12)\ge3/2$, whence
\[
 -\Delta V''
 \ge\frac{1-x}{x^2}+\frac{x}{(1-x)^2}\ge4.
\]
Indeed, the geometric mean of the two displayed fractions is $1/\sqrt{x(1-x)}\ge2$.
Suppose one exponent vanishes.  If $k=0$, set
\[
 c_0=m(m+\tfrac12),\quad c=m/2-1+\Omega,
 \quad \vartheta=\frac{x}{1-x};
\]
if $\ell=0$, set
\[
 c_0=m(m-\tfrac12),\quad c=3m/2-1+\Omega,
 \quad \vartheta=\frac{1-x}{x}.
\]
In either case $c_0>0$, $\vartheta>0$, $c\ge m/2-1+\Omega\ge0$, and
\[
 V=c-c_0\vartheta,
 \qquad -\Delta V''=2c_0\vartheta(1+\vartheta).
\]
For $0\le c\le1$,
\[
 (c-c_0\vartheta)^2+2c_0\vartheta(1+\vartheta)
 =c^2+2c_0(1-c)\vartheta+c_0(c_0+2)\vartheta^2>c^2.
\]
For $c\ge1$, the same expression equals
\[
 c_0(c_0+2)\left(\vartheta-\frac{c-1}{c_0+2}\right)^2
 +1+\frac{2(c-1)(c+c_0+1)}{c_0+2}>1,
\]
with strictness also at $c=1$ because $\vartheta>0$.
\end{proof}

Assume throughout the common-zero analysis that $\Omega\ge0$ and
$-\min\{\Omega^2,1\}\le\chi$.  At a hypothetical common zero, elimination
of $V'$ in
\eqref{eq:remote-gauge-identities} gives
\[
 0=V^2-\Delta V''+\chi
   +(V+m+1)\frac{d^2}{\Delta}.
\]
The first three terms have strictly positive sum.  Hence
\begin{equation}\label{eq:remote-negative-potential}
 V<-(m+1),\qquad d\ne0.
\end{equation}
Define
\[
 \zeta=k-\frac14-mx,
 \qquad Y=\frac{\zeta^2-1/16}{\Delta}.
\]
In terms of $Y$ and $\zeta$, the formulas for $V$ and $d$ become
\begin{equation}\label{eq:remote-square-completion}
 V=m+\Omega-1-Y,
 \qquad d=-2\zeta-(1-2x).
\end{equation}
By \eqref{eq:remote-negative-potential},
$Y>2m+\Omega$ and $|\zeta|>1/4$.  Define
$t=(1-2x)/(2\zeta)$, so $|t|<2$.  Substituting in $w$ gives $w=2\zeta\{Y-m(3+2t)-(1+t)\Omega\}$. The first identity below
now follows from $w=0$, and the second follows from $4\Delta=1-4\zeta^2t^2$ and the
definition of $Y$.
\begin{equation}\label{eq:remote-balance-equations}
 Y=m(3+2t)+(1+t)\Omega,
 \qquad
 \zeta^2=\frac{4Y+1}{16(1+Yt^2)}.
\end{equation}

\begin{lemma}[Bounds for the parameter $t$]
\label{lem:remote-feasible-regions}
At a common zero, either
\[
 0\le t<\frac45,
 \qquad t<\frac34\quad\hbox{when }2\le m\le3,
\]
or $t=-\tau<0$. The latter case cannot occur when $m=2$; for
$m>2$,
\[
 0<\tau<\tau_m:=\frac{m-2}{4m}<\frac14,
 \qquad 0\le\Omega\le\Omega_{\max}(\tau,m),
\]
with
\[
 \Omega_{\max}(\tau,m)
 =\frac{m\{(8m+2)\tau^2+(1-11m)\tau+2m-4\}}
 {(1-\tau)((4m+1)\tau+2)}.
\]
\end{lemma}
The proof is given in Appendix~\ref{app:remote-sign}.

For $w=0$, $\zeta\ne0$ and $|t|<2$, we have
$16\Delta(1+Yt^2)=4-t^2>0$. With
$Y=m(3+2t)+(1+t)\Omega$ and $V=m+\Omega-1-Y$, put
\[
\begin{aligned}
 P_m(t,\Omega)
 ={}&(4-t^2)(V^2+2m^2+2Y+2m\Omega)\\
 &+4(4Y+1)(t-1)(m+tY).
\end{aligned}
\]
The calculation in Appendix~\ref{app:remote-sign-polynomial} gives
\begin{equation}\label{eq:remote-critical-value}
 (4-t^2)u=P_m(t,\Omega)-(4-t^2)(2m\Omega-\chi).
\end{equation}

\begin{lemma}[Sign of $P_m(t,\Omega)$]
\label{lem:remote-critical-sign}
Let $m\ge2$ and $\Omega\ge0$. Using the bounds defined in
Lemma~\ref{lem:remote-feasible-regions}, suppose either $0\le t<4/5$, with $t<3/4$ if
$m\le3$, or $m>2$, $t=-\tau$, $0<\tau<\tau_m$ and $\Omega\le\Omega_{\max}(\tau,m)$. Then
\[
 P_m(t,\Omega)<0.
\]
\end{lemma}
See Appendix~\ref{app:remote-sign} for the proof.

\begin{theorem}[Degree-dependent exclusion of common zeros]
\label{thm:remote-degree-growing-gap}
Let $k,\ell\in\{0\}\cup[1,\infty)$, $m=k+\ell\ge2$, and
$g=x^k(1-x)^\ell$. If
\[
 \Omega\ge0,
 \qquad -\min\{\Omega^2,1\}\le\chi\le2m\Omega,
\]
then $T_{\Omega,\chi}g$ and $T_{\Omega,\chi}(xg)$ have no common zero in
$(0,1)$.
\end{theorem}
\begin{proof}
At a hypothetical common zero, the identities
\eqref{eq:remote-gauge-identities}, the lower bound in
Lemma~\ref{lem:remote-two-pole-coercivity}, and
Lemma~\ref{lem:remote-feasible-regions} apply; these use only the lower bound
on $\chi$.  The upper bound $\chi\le2m\Omega$ and
\eqref{eq:remote-critical-value} give
\[
 (4-t^2)u
 \le P_m(t,\Omega)<0
\]
by Lemma~\ref{lem:remote-critical-sign}.  Since $|t|<2$, this contradicts
$u=0$.
\end{proof}

\subsection{\texorpdfstring{Four zeros $\pm\alpha\pm i\beta$ with large $\beta$}{Four zeros with large imaginary parts}}\label{sec:remote-quartets}
A quartet of zeros $\pm\alpha\pm i\beta$ of $H$, with
$\alpha,\beta>0$, gives the two zeros $(\alpha\pm i\beta)^2-1/4$ of
$h(\lambda+1/4)$. The monic quadratic with these two zeros is
$(\lambda+\beta^2-\alpha^2+1/4)^2+4\alpha^2\beta^2$.
\begin{proposition}[A cutoff independent of $\beta$]\label{prop:remote-quartet}
Let $W\ge0$, $0\le\alpha\le W$, $\beta\ge0$, $\beta^2\ge2W^2$, and
$n\ge\max\{2,\lceil4W^2\rceil\}$. Then
\[
 Q_{\alpha,\beta}=\bigl(J_{1/2,3/2}+(\beta^2-\alpha^2+\tfrac14)\Id\bigr)^2
 +4\alpha^2\beta^2\Id
\]
preserves $E_{n+1}$. Reflection gives the same conclusion with
$J_{1/2,3/2}$ replaced by $J_{3/2,1/2}$. Consequently, the same bound
applies to any finite product of these operators.
\end{proposition}
\begin{proof}
Apply \cite[Theorem~4.5]{JinSharpSamples} with $\nu=1/2$ and $N=n+1$.
For $k+\ell=n$ we use Theorem~\ref{thm:remote-degree-growing-gap}
in place of \cite[Proposition~4.7]{JinSharpSamples}. For $0\le\tau\le1$,
put $\Omega_\tau=\beta^2+5/4-\tau\alpha^2$ and
$\chi_\tau=4\tau\alpha^2\beta^2$. Since $4\alpha^2\le n$ and
$\alpha^2\le\beta^2/2$,
\[
 \Omega_\tau\ge\beta^2/2+5/4>0,\qquad
 \chi_\tau\le n\beta^2<2n\Omega_\tau.
\]
Also $\chi_\tau\ge0$ and $(\Omega_\tau-1)^2+\chi_\tau\ge0$.
At $\tau=0$ the operator is the square of a positive shift and preserves
$E_{n+1}$ by the proof of Corollary~\ref{cor:positive-factors}.
The inequalities and the common-zero exclusion verify the remaining
hypotheses along the path. The diagonal entries in degrees $n,n+1$
are positive. Reflection exchanges the parameters, and the conclusion
persists under finite composition.
\end{proof}

\subsection{Eventual interlacing and applications}
We use the quotient identities of Section~1.4 at unit spacing,
with $J$ chosen according to parity as above.

If $h(J+\tfrac14\Id)$ preserves $E_{n+1}$ and both
affine degrees, the quotient polynomials weakly
interlace by the pencil argument of Section~1.2.
The positive prefactors and the increasing change
of variable $X=4x-2$ preserve interlacing.

\begin{lemma}[Grouping the factors of the canonical product]
\label{lem:sampling-factor-split}
Let $H\not\equiv0$ be real entire of either parity and order less than two with
zeros in $|\operatorname{Re}u|\le W$. Use the genus-zero product
\[
 h(\lambda+\tfrac14)
 =c(\lambda+\tfrac14)^{\operatorname{ord}_0h}
 \prod_{\substack{h(r)=0\\r\ne0}}
 \left(1-\frac{\lambda+1/4}{r}\right),
\]
where $c\in\R\setminus\{0\}$ and the zeros
are repeated according to multiplicity.
In every truncation include the constant and all factors
listed in part (1) below.
Add the remaining factors in conjugate pairs or singly for real factors,
eventually including each with its full multiplicity. These real polynomial truncations converge locally uniformly to $h(\lambda+1/4)$.
Up to nonzero real constants the factors are as follows.
\begin{enumerate}
\item The factors $\lambda+1/4$ from zeros of $h$ at zero, the real
pairs $\pm\alpha$ of nonzero zeros of $H$, and the quartets
$\pm(\alpha\pm i\beta)$ with $\alpha,\beta>0$ and $\beta^2<2W^2$
give a finite product with all zeros of modulus at most $3W^2+1/4$.
\item For each remaining quartet $\pm(\alpha\pm i\beta)$ we have $\alpha^2\le W^2$ and
$\beta^2\ge2W^2$. The corresponding factor evaluated at $J$ is a nonzero scalar multiple
of $Q_{\alpha,\beta}$ in Proposition~\ref{prop:remote-quartet} or of its reflection.  A pure imaginary pair $\pm i\beta$ similarly gives a nonzero
scalar multiple of $J+(\beta^2+1/4)\Id$.
\end{enumerate}
On each $\R_{\le d}[x]$ the operators converge coefficientwise on every
input to $h(J+\tfrac14\Id)$, by convergence on the finite Jacobi spectrum.
\end{lemma}
\begin{proof}
For $r>0$, $\max_{|z|=r^2}|h(z)|=r^{-\epsilon}\max_{|u|=r}|H(u)|$. Hence $h$ has order
less than one, and its Hadamard product has genus zero with no nonconstant exponential
factor \cite[Chapter~I]{LevinEntire}. The zeros in part (1) come from
the compact rectangle $|\operatorname{Re}u|\le W$,
$|\operatorname{Im}u|\le\sqrt{2}W$, hence are finite in number.
Their images $u^2-1/4$ have modulus at most $3W^2+1/4$.
The remaining factors are those in (2). Absolute convergence gives
locally uniform convergence and thus convergence on each finite spectrum.
\end{proof}

\begin{theorem}[Eventual interlacing of centered binomial samples]\label{thm:uniform-sampling}
There is an absolute constant $C_*\ge4$ with the following property.  Let
$H\not\equiv0$ be a real even or odd nonpolynomial entire function of order
less than two, and suppose that every zero $\rho$ of $H$ satisfies
$|\operatorname{Re}\rho|\le\sigma$, where $\sigma\ge0$. For $\delta>0$ put $W=\sigma/\delta$.  If
\[
 n\ge\left\lceil C_*(1+W^2)\right\rceil,
\]
then $C_{n,\delta}(H)$ and $C_{n+1,\delta}(H)$ have exact degrees $n$ and
$n+1$, all their roots are simple and lie in $(-2,2)$, and their roots
strictly interlace. For fixed $W$, the cutoff is independent of the number,
locations, and multiplicities of the zeros of $H$.

For every nonzero real polynomial $H$ satisfying the same parity and strip conditions, the
same cutoff gives exact degrees $n,n+1$, zeros in $[-2,2]$, and weak interlacing.
\end{theorem}

\begin{proof}
By scaling take $\delta=1$ and strip half-width $W$. Let $C_{\rm samp}$
be the constant in Theorem~\ref{thm:linear-cutoff} for
the parameter pairs $(3/2,1/2)$ and $(1/2,3/2)$.
Set $C_*=\max\{4,3C_{\rm samp}\}$ and take
$m\ge\lceil C_*(1+W^2)\rceil$.
Then $m\ge2$, $m\ge4W^2$, and
$m\ge C_{\rm samp}(5/4+3W^2)$.
Thus every truncation in Lemma~\ref{lem:sampling-factor-split}
preserves $E_{m+1}$: apply Theorem~\ref{thm:linear-cutoff} to part (1),
Proposition~\ref{prop:remote-quartet} to the remaining quartets and
the proof of Corollary~\ref{cor:positive-factors} to positive shifts.
Since $m+1/2>W$, the multipliers $h((j+1/2)^2)$ for $j=m,m+1$
are nonzero. Convergence on the finite spectrum and closedness of
$E_{m+1}$ give preservation and both degrees for $h(J+\tfrac14\Id)$.

Put $P=h(J+\tfrac14\Id)x^n$ and $Q=h(J+\tfrac14\Id)x^{n+1}$.
Take $m=n,n+1$ in turn. The image of $x^m$ has one zero at infinity
in $E_{m+1}$, so all finite zeros lie in $[0,1]$. The pencil argument
above gives weak interlacing of $P,Q$. This proves the polynomial assertion too.

For nonpolynomial $H$ the genus-zero product is infinite. Since the
zeros are discrete in the strip, we can choose imaginary pairs or
quartets with imaginary parts $\pm\beta_j$ and $C_j=\beta_j^2>2W^2$
tending to infinity. Fix $n$ as above.
For the selected pair $\pm i\beta_j$ or quartet
$\pm\alpha_j\pm i\beta_j$, put
\[
 p_{j,C}(\lambda)=
 \begin{cases}
 \lambda+C+\tfrac14,&\text{pair},\\
 (\lambda+C+\tfrac14-\alpha_j^2)^2+4\alpha_j^2C,&\text{quartet}.
 \end{cases}
\]
Let $d_j=\deg p_{j,C_j}$.
For small real $s$, replace $H(u)$ by
\[
 H(u)
 \frac{p_{j,C_j/(1+s)}(u^2-\tfrac14)}
      {p_{j,C_j}(u^2-\tfrac14)}.
\]
The apparent poles are removable.
Within the selected group, $\beta_j$ is replaced by $\beta_j/\sqrt{1+s}$.
Reality, parity and the strip bound are unchanged.
The ratio tends to one at infinity, so the order is unchanged.
The map taking the original images to the new ones is
\[
 U_{j,s}=p_{j,C_j/(1+s)}(J)p_{j,C_j}(J)^{-1}.
\]
Only the selected factor is inverted, and it is positive on the spectrum.
On the eigenspace of $J$ with eigenvalue $\lambda$,
$U'_{j,0}=\left.\partial_sU_{j,s}\right|_{s=0}$ has multiplier
\[
 G_j(\lambda)=
 -C_j\frac{\left.\partial_Cp_{j,C}(\lambda)\right|_{C=C_j}}
              {p_{j,C_j}(\lambda)}.
\]
By
\cite[Section~5.1, equation~(30)]{JinSharpSamples},
\[
 G_j(\lambda)-G_j(0)=d_j\lambda/C_j+O(C_j^{-2})
\]
uniformly on this finite spectrum since the real parts are bounded by $W$.
Hence
\[
 \frac{C_j}{d_j}\bigl(U'_{j,0}-G_j(0)\Id\bigr)\longrightarrow J.
\]
Since the operator space on $\R_{\le n+1}[x]$ is finite-dimensional,
$J$ belongs to the span of $\Id$ and the operators $U'_{j,0}$.
For both signs of sufficiently small $s$, the weak assertion
for the perturbed function gives exact degrees and zeros in $I$
for $U_{j,s}P$ and $U_{j,s}Q$. Moreover,
$U_{j,s}(Q+tP)$ is real-rooted for every real $t$.
The span condition therefore gives strict interlacing
and simple interior zeros by \cite[Lemma~5.2]{JinSharpSamples}.
The quotient identities transfer these conclusions
to $(-2,2)$.
\end{proof}

For large $W$ take $n=\lfloor4W^2\rfloor-2$ and $H(u)=u^2-W^2$ at
unit spacing. Put $\alpha=1/4-W^2$ and $y=X+2$. By the monomial
identity in the proof of \cite[Lemma~4.2]{JinSharpSamples}, for $j=n,n+1$,
\[
 C_{j,1}(H)(y-2)=a_j y^{j-1}(y-r_j),\qquad
 a_j=j(j+1)+\alpha>0,\qquad r_j=4j(j+1/2)/a_j.
\]
Since
\[
 \tfrac14+\frac{n(n+1)}{4n+3}<\frac n4+\frac5{16}<W^2,
\]
cross multiplication gives $r_n>r_{n+1}>0$. After cancelling $y^{n-1}$,
the root $r_n$ lies outside $[0,r_{n+1}]$, so weak interlacing fails.
By closedness of weak interlacing in fixed degrees, failure persists
for $(u^2-W^2)\cosh(\epsilon u)$ with small $\epsilon>0$. This
nonpolynomial even function has order one and all zeros in the closed
strip. Thus $N_{\min}(W)\ge n+1=\lfloor4W^2\rfloor-1$, giving
$N_{\min}(W)\ge4W^2-O(1)$. The same cutoff in the proof of Theorem~\ref{thm:uniform-sampling}
gives $N_{\min}(W)\le C_*(1+W^2)$. This proves the following corollary.

\begin{corollary}[Optimal quadratic growth order]\label{cor:quadratic-order}
As $W\to\infty$,
\[
 4W^2-O(1)\le N_{\min}(W)\le C_*(1+W^2).
\]
In particular, $N_{\min}(W)=\Theta(W^2)$.  No optimal upper leading
constant is asserted.
\end{corollary}

For a number field $K$ of signature $(r_1,r_2)$ and absolute discriminant
$D_K$, use the normalization
\[
 \Gamma_{\R}(s)=\pi^{-s/2}\Gamma(s/2),\qquad
 \Gamma_{\C}(s)=2(2\pi)^{-s}\Gamma(s),
\]
\[
 \Lambda_K(s)=D_K^{s/2}\Gamma_{\R}(s)^{r_1}
 \Gamma_{\C}(s)^{r_2}\zeta_K(s),\qquad
 \Xi_K(s)=s(s-1)\Lambda_K(s),
\]
and, for each integer $r\ge0$, put
\[
 H_{K,r}(u)=\frac{\dd^r}{\dd u^r}\Xi_K(1/2+u).
\]
By \cite[Lemma~2.3 and Section~6]{JinSharpSamples}, $H_{K,r}$ is real
entire, nonpolynomial, of order at most one and parity $(-1)^r$, with
all zeros in $|\operatorname{Re}u|\le1/2$.

\begin{corollary}[A uniform cutoff for completed Dedekind zeta derivatives]\label{cor:dedekind-uniform}
Let $K$ range over all number fields and let $r\ge0$ be an integer.  For the functions
$H_{K,r}$ defined above and every fixed spacing $\delta>0$, one cutoff
\[
 n\ge\left\lceil C_*\left(1+\frac{1}{4\delta^2}\right)\right\rceil
\]
ensures that $C_{n,\delta}(H_{K,r})$ and $C_{n+1,\delta}(H_{K,r})$
have exact degrees $n$ and $n+1$, have simple zeros in $(-2,2)$, and strictly
interlace, simultaneously for every $K$ and $r$.  For each pair the derivative
order $r$ is fixed; no interlacing relation between orders
$r$ and $r+1$ is asserted.
\end{corollary}
\begin{proof}
Every $H_{K,r}$ has the analytic properties required by
Theorem~\ref{thm:uniform-sampling}, with strip half-width $1/2$.
The theorem gives the asserted cutoff because its constant is absolute
and depends on neither the number field nor the derivative order.
\end{proof}

\section{Open questions}\label{sec:relation}
The results above lead to three open questions.

First, for fixed $a,b>0$, do $N_E(a,b;R)/R$ and $N_R(a,b;R)/R$ have limits as
$R\to\infty$? If either limit fails to exist, determine the corresponding upper and lower
limits. Theorem~\ref{thm:linear-cutoff} gives the limit
$\max\{1,2/a,2/b\}$ for the cutoff restricted to real-rooted $p$.
Is this also the limit of $N_E(a,b;R)/R$? For each of the two input
classes, can an irreducible quadratic require a larger cutoff than all
real linear factors subject to the same bound on the moduli of their zeros?

Second, classify the boundary cases in
Theorem~\ref{thm:coefficient-criterion}, where one of the endpoint
inequalities becomes an equality, and extend the coefficient criterion to
other leading coefficients and higher differential orders.

Third, does $N_{\min}(W)/W^2$ tend to $4$ as $W\to\infty$? If it does not, determine its
lower and upper limits.

\appendix
\section{Proof of the uniform local P\'olya factorization}
\label{app:local-polya-proof}
\begin{proof}[Proof of Lemma~\ref{lem:local-polya}]
We argue by induction for all orders $r\ge0$. After multiplication by a
fixed sign the leading coefficients are positive, which suffices for
$r=0$. For $r\ge1$ let $u_j$ solve $L_ju_j=0$ with $u_j(y_0)=1$
and $u_j^{(k)}(y_0)=0$ for $1\le k<r$. Continuous dependence gives
a common interval about $y_0$ on which $u_j$ and its limit are positive
for large $j$. The solutions converge there in $C^{2r}_{\rm loc}$,
by differentiating the normalized equation up to $r$ times. Since
$L_j(u_j\,\cdot)$ annihilates constants,
\[
 L_j(u_jv)=M_j v',
\]
where $M_j$ has order $r-1$, leading coefficient $q_{r,j}u_j$ and
coefficients converging in $C^{r-1}_{\rm loc}$. Apply induction to $M_j$
on a possibly smaller interval and take $v=u/u_j$ to obtain
\eqref{eq:polya-factorization}. Positive factors preserve multiplicities,
and each differentiation loses at most one zero by Rolle's theorem.
\end{proof}

\section{Sign estimates for Theorem~\ref{thm:remote-degree-growing-gap}}
\label{app:remote-sign}
\subsection{\texorpdfstring{Bounds for $t\ge0$ and $t<0$}{Bounds for t >= 0 and t < 0}}
\begin{proof}[Proof of Lemma~\ref{lem:remote-feasible-regions}]
Suppose $t\ge3/4$.  Then $mt>1$ and
\[
 \zeta(1-mt)=k-\frac14-\frac m2.
\]
If $k=0$, this forces $\zeta>0$, contrary to
$\zeta=-1/4-mx<0$.  If $\ell=0$, it forces $\zeta<0$. With $v=1-x$ we have $\zeta=mv-1/4<0$, hence $0<v<1/(4m)$. Thus $t=(1-2v)/(1/2-2mv)>2$,
since $1-2v>1-4mv$. This contradicts $|t|<2$.  Thus both
exponents are at least one, and
\[
 |\zeta|\le\frac{2m-3}{4(mt-1)}.
\]
Together with \eqref{eq:remote-balance-equations}, this implies
\[
 (4Y+1)(mt-1)^2-(2m-3)^2(1+Yt^2)\le0.
\]
The coefficient of $Y$ is positive for $m\ge2$, $t\ge3/4$, because
\[
 4(mt-1)^2-(2m-3)^2t^2=(3t-2)(4mt-3t-2)>0.
\]
Substituting $Y\ge m(3+2t)$ gives
\[
 F_m(t)
 =m^2(24t^3+21t^2-24t-4)
 +m(-18t^3-27t^2+6t+24)-8\le0.
\]
For $m\ge2$,
\[
 F_m'(t)=m\{(m-2)(72t^2+42t-24)
              +(90t^2+30t-42)\}>0
 \qquad(t\ge3/4),
\]
since both quadratics are positive on this interval.
Moreover
\[
 F_m(4/5)=\frac{316m^2+288m-1000}{125}>0\quad(m\ge3),
\]
while
\[
 F_m(3/4)=\frac{-2m^2+183m-256}{32}>0
 \quad(2\le m\le3).
\]
This proves the bounds when $t\ge0$.

Now write $t=-\tau<0$.  The inequality
$V<-(m+1)$ in \eqref{eq:remote-negative-potential} gives
$0<\tau<m/(2m+\Omega)\le1/2$.  Using $0\le k\le m$ together with
$\zeta(1+m\tau)=k-\tfrac14-\tfrac m2$ yields
\[
 |\zeta|\le\frac{2m+1}{4(1+m\tau)}.
\]
Substitution in \eqref{eq:remote-balance-equations} gives
\[
 (2-\tau)\left[(1-\tau)((4m+1)\tau+2)\Omega
 -m\{(8m+2)\tau^2+(1-11m)\tau+2m-4\}\right]\le0.
\]
The quadratic polynomial in braces is strictly decreasing on $[0,1/2]$,
since its derivative satisfies
\[
 2(8m+2)\tau+1-11m\le3-3m<0.
\]
At $\tau_m=(m-2)/(4m)$ it equals
\[
 -\frac{(m-2)(m+2)(2m+1)}{8m^2}.
\]
The coefficient of $\Omega$ inside the brackets is positive, so the quadratic in braces must
be nonnegative. For $m=2$ it vanishes at $\tau=0$ and is negative for $\tau>0$ in the range
under consideration. For $m>2$, the stated bounds on
$\tau$ and $\Omega$ follow.
\end{proof}

\subsection{Sign calculation for the reduced polynomial}
\label{app:remote-sign-polynomial}
Differentiate $Y=(\zeta^2-1/16)/\Delta$ before imposing $w=0$. Then $\Delta
Y'=-2\zeta(m+tY)$ and $\Delta Y''=2m^2+2Y-2\Delta'Y'$. Substitution in $u$ gives
$u=V^2+2m^2+2Y+4\zeta^2(t-1)(m+tY)/\Delta+\chi$. From \eqref{eq:remote-balance-equations} and $4\Delta=1-4\zeta^2t^2$ we obtain
$\Delta=(4-t^2)/(16(1+Yt^2))$, so $\zeta^2/\Delta=(4Y+1)/(4-t^2)$.
Substitution gives \eqref{eq:remote-critical-value}, where
\[
 P_m(t,\Omega)
 =p_2(t)\Omega^2+p_1(m,t)\Omega+p_0(m,t),
\]
\[
 p_2=15t^4+16t^3-12t^2-16t,
\]
\[
 p_1=m(60t^4+92t^3-34t^2-80t-8)
          -2t^2+12t+8,
\]
\[
 p_0=m^2(60t^4+120t^3-6t^2-96t-24)
          +m(-6t^2+24t+36)+4-t^2.
\]

\begin{proof}[Proof of Lemma~\ref{lem:remote-critical-sign}]
For $m\ge2$ the coefficients of $\partial_t p_0$ have signs
$+,+,-,-$ in descending powers. By Descartes' rule there is exactly
one positive root, so $p_0$ decreases and then increases on $[0,\infty)$.
The endpoint values
\[
 p_0(m,0)=-24m^2+36m+4<0,
\]
\[
 p_0(m,3/4)=\frac{-1905m^2+3240m+220}{64}<0
 \quad(2\le m\le3),
\]
\[
 p_0(m,4/5)=\frac{-2328m^2+6420m+420}{125}<0
 \quad(m\ge3)
\]
show that $p_0<0$ for all $t\ge0$ allowed by
Lemma~\ref{lem:remote-feasible-regions}.  Moreover,
\[
 p_2(t)=4t(7t+4)(t-1)+t^3(15t-12)\le0
 \qquad(0\le t<4/5),
\]
and
\[
 p_1\le-8m+8+(12-16m)t-(2m+2)t^2<0.
\]
The difference between the left side and this upper bound is
$4mt(5t-4)(3t^2+7t+4)\le0$.  Together with $p_0<0$ and $p_2\le0$,
this gives $P_m(t,\Omega)<0$ for $\Omega\ge0$.

For $t<0$, put $t=-\tau$ and
$\tau_m=(m-2)/(4m)$, so $m>2$ and $0<\tau<\tau_m<1/4$.  Since
\[
 p_2(-\tau)=\tau(16-12\tau-16\tau^2+15\tau^3)>12\tau>0,
\]
$P_m(-\tau,\Omega)$ is convex in $\Omega$.  At $\Omega=0$ it equals $p_0(m,-\tau)$. In $p_0(m,-\tau)$ the terms of degree at least two in $\tau$ sum to
$60m^2\tau^3(\tau-2)-(6m^2+6m+1)\tau^2<0$. Bound the remaining linear term using
$\tau<(m-2)/(4m)$. Thus
\[
 p_0(m,-\tau)
 \le(96m^2-24m)\tau-24m^2+36m+4
 \le-18m+16<0.
\]
At the other feasible endpoint,
\[
 P_m(-\tau,\Omega_{\max})
 =\frac{(4-\tau^2)\widetilde P_m(\tau)}
 {(1-\tau)^2((4m+1)\tau+2)^2},
\]
where
\begin{align*}
 \widetilde P_m(\tau)={}&(-23m^4+26m^3+31m^2+10m+1)\tau^4\\
 &+(44m^4-66m^3-16m^2+6m+2)\tau^3\\
 &+(-20m^4+34m^3-78m^2-28m-3)\tau^2\\
 &+(16m^3+64m^2-8m-4)\tau-8m^3+20m+4.
\end{align*}
Writing $\widetilde P_m=\sum_{j=0}^4a_j\tau^j$, one has
\[
 -\frac{15}{16}m^4-a_4
 =\frac{(m-2)(353m^3+290m^2+84m+8)}{16}\ge0,
\]
\[
 a_3-(7m^4+6m+2)=m^2(m-2)(37m+8)\ge0,
 \qquad a_1>0,
\]
and
\[
 4a_2+a_3=-2(18m^4-35m^3+164m^2+53m+5)<0.
\]
Since $0\le\tau\le\tau_m<1/4$,
\[
 \widetilde P_m(\tau)
 \le a_0+a_1\tau+\tau^2(a_2+a_3/4)
 \le a_0+a_1\tau_m
 =-20-\frac{(m-2)(4m^3+14m+1)}m<0.
\]
Convexity proves the required sign throughout the interval
$0\le\Omega\le\Omega_{\max}(\tau,m)$. The case $t<0$ does not occur when $m=2$.
\end{proof}

\section*{Acknowledgments}
The author was supported by the National Research Foundation of Korea (NRF)
grant funded by the Korea government (MSIT) (No.~RS-2026-25601245).

\section*{Declaration of AI Use}
OpenAI's ChatGPT was used for language and LaTeX editing, organization,
exploratory searches, and preliminary suggestions related to mathematical
content. The author independently verified all statements, proofs,
computations, and references and takes full responsibility for the manuscript.

\end{document}